\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{needspace,placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{tcolorbox}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[unicode]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\definecolor{proofblue}{RGB}{35,80,105}
\definecolor{proofgray}{RGB}{91,98,105}
\hypersetup{
  colorlinks=true,linkcolor=proofblue,citecolor=proofblue,urlcolor=proofblue,
  pdftitle={Anomalous Dissipation for the Navier--Stokes Equations with a Viscosity-Independent Force},
  pdfauthor={Tao Tao, Baishu Zeng, Haiqi Zhang}
}
\tikzset{
  diagram box/.style={draw=proofgray!75,fill=proofgray!5,rounded corners=1.2pt,
    align=center,inner xsep=5pt,inner ysep=5pt,font=\small},
  diagram focus/.style={diagram box,draw=proofblue,fill=proofblue!8},
  diagram arrow/.style={-{Stealth[length=2mm]},semithick,draw=proofgray},
  diagram note/.style={align=center,font=\footnotesize,text=black}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\diver}{\operatorname{div}}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}

\allowdisplaybreaks[1]

\makeatletter
\let\@author\@empty
\newcommand{\paperauthorcontacts}{}
\RenewDocumentCommand{\author}{o m}{%
  \ifx\@author\@empty
    \gdef\@author{#2}%
  \else
    \g@addto@macro\@author{\and #2}%
  \fi
}
\NewDocumentCommand{\address}{m}{%
  \g@addto@macro\paperauthorcontacts{%
    \smallskip
    \textsc{#1}\par\nobreak
  }%
}
\NewDocumentCommand{\email}{m}{%
  \g@addto@macro\paperauthorcontacts{%
    \textit{Email address:} \href{mailto:#1}{\nolinkurl{#1}}\par
  }%
}
\makeatother

\title{Anomalous Dissipation for the Navier--Stokes Equations with a Viscosity-Independent Force}

\author[T.~Tao]{Tao Tao}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{taotao@sdu.edu.cn}

\author[B.~Zeng]{Baishu Zeng}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{bsZeng05@163.com}

\author[H.~Zhang]{Haiqi Zhang}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{ZHQAQ2024@outlook.com}

\date{}

\begin{document}
\maketitle
\vspace{-1.5\baselineskip}

\begin{abstract}
We construct classical solutions of the incompressible Navier--Stokes equations on the three-dimensional torus that exhibit anomalous viscous dissipation with a common smooth initial datum and a viscosity-independent force. For every prescribed fraction in \((0,1)\), the initial datum and force can be chosen so that the solutions dissipate at least that fraction of the initial kinetic energy over a fixed time interval for every sufficiently small positive viscosity. The force is smooth and compactly supported in time, with values in \(C^\alpha\) for every \(0<\alpha<1\), and the velocities are uniformly bounded in \(L^\infty\). The construction uses a two-and-a-half-dimensional reduction and mixing pulses generated by planar shear commutators. Vanishing time moments suppress the residual velocities left by viscous pulse responses, while Fourier-energy estimates and a viscosity-uniform phase-selection argument produce a single deterministic force valid throughout the small-viscosity range. We also prove that the horizontal velocities converge, uniformly in time in every spatial \(C^\alpha\) norm with \(0<\alpha<1\), to an explicit forced Euler flow, and that their viscous dissipation vanishes.
\end{abstract}

\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\parindent=1.5em\indent#1}
\footnotetext[0]{%
  \textit{Date:} 23 November 2026.\par
  \textit{2020 Mathematics Subject Classification.}
  Primary 35Q30. Secondary 35Q49, 76F25.\par
  \textit{Key words and phrases.}
  Anomalous dissipation, Navier--Stokes equations, viscosity-independent forcing.}
\endgroup
\makeatother

\section{Introduction}

Anomalous viscous dissipation describes the persistence of kinetic energy
dissipation as viscosity tends to zero. It is central to Kolmogorov's
theory of turbulence~\cite{K41} and to the mathematical study of
incompressible fluids. For the forced Navier--Stokes equations, a natural
question is whether this phenomenon can arise from a single initial datum
and a single external force. We construct such an example on the
three-dimensional torus for every sufficiently small positive viscosity.

\subsection{The fixed-force question}

Let \(\T^d:=\R^d/\mathbb Z^d\) be equipped with normalized Lebesgue measure.
We consider the incompressible Navier--Stokes equations for
\((t,\mathbf x)\in[0,1]\times\T^3\),
\begin{align} \label{eq:NS-main}
    \left \{
    \begin{aligned}
& \partial_t u^\nu+u^\nu\cdot\nabla u^\nu+\nabla p^\nu
 =\nu\Delta u^\nu+f,\\
& \diver u^\nu=0,\\
&  u^\nu(0)=u_0,
 \end{aligned}
    \right .
\end{align}
where both \(u_0\) and \(f\) are independent of \(\nu\). For a classical
solution, the energy balance reads
\[
 \frac12\norm{u^\nu(t)}_{L^2(\T^3)}^2+
 \nu\int_0^t \norm{\nabla u^\nu(s)}_{L^2(\T^3)}^2\dd s
 =\frac12\norm{u_0}_{L^2(\T^3)}^2+
 \int_0^t\int_{\T^3} f(s,\mathbf x)\cdot u^\nu(s,\mathbf x)
           \dd\mathbf x\,\dd s .
\]
We write
\begin{equation}
 \mathcal D_\nu(u^\nu;t):=\nu\int_0^t
       \norm{\nabla u^\nu(s)}_{L^2(\T^3)}^2\dd s .
\end{equation}
For \(T\in(0,1]\), we say that the solutions exhibit anomalous viscous
dissipation (a dissipation anomaly) on \([0,T]\) if 
\begin{equation*}\tag{AD}\label{eq:anomalous-dissipation}
 \liminf_{\nu\downarrow0} \mathcal D_\nu(u^\nu;T)>0 .
\end{equation*}
The relation between this condition and the energy balance of limiting
Euler solutions is discussed in~\cite{Cheskidov}.

Bru\`e and De Lellis~\cite[Theorems~1.1 and~3.1]{BDL} constructed classical
solutions of the forced three-dimensional Navier--Stokes equations
exhibiting anomalous dissipation along a sequence of viscosities tending
to zero, with a common smooth initial datum and viscosity-dependent
forces converging in \(C_t C^\alpha_x\) for every \(0<\alpha<1\). They asked whether the forces could be chosen independent
of viscosity~\cite[Question~2.1]{BDL}. This requirement constrains the
construction across all spatial and temporal scales, since each velocity
must solve the Navier--Stokes equations with the same prescribed force.
Li~\cite[Theorem~1.1]{LiSpiral} obtained anomalous dissipation along a
sequence of viscosities tending to zero for the forced three-dimensional
equations by alternating radial and angular shears in an annulus. The
solutions have a common smooth initial datum, and their viscosity-dependent
forces converge in \(C_t C^\alpha_x\) for every \(0<\alpha<1\).

Other works have developed several aspects of anomalous dissipation
for forced flows. Bru\`e, Colombo, Crippa, De Lellis, and
Sorella~\cite{BCCDS} obtained examples with viscosity-dependent
forces and uniform velocity bounds in \(L^3_t C^{1/3-\rho}_x\) for every
prescribed \(0<\rho<1/3\). Cheskidov and Peng~\cite{CP} established an
Onsager-critical energy criterion adapted to two-and-a-half-dimensional
flows and constructed examples demonstrating its sharpness. Johansson
and Sorella~\cite[Theorem~1.5]{JS} produced anomalous dissipation with
time-independent forces and a continuous limiting kinetic-energy profile,
while allowing the forces and initial data to depend on viscosity. These
results address complementary constraints on the forcing, the regularity
of the velocities, and the temporal structure of dissipation.

\subsection{Main result}

Write \(C^\alpha_\sigma(\T^d)\) for the real divergence-free fields in
\(C^\alpha(\T^d;\R^d)\). For a Banach space \(X\), the smooth
\(X\)-valued functions with compact time support in \((0,1)\) form
\(C_c^\infty((0,1);X)\). We use
\(C^{1+\beta/2,\,2+\beta}\) to denote the parabolic H\"older space with
time regularity \(1+\beta/2\) and spatial regularity \(2+\beta\).

Our main result provides a viscosity-independent force that produces any
prescribed dissipation fraction strictly below one. The force is smooth and
compactly supported in time with values in every spatial H\"older class
below Lipschitz regularity.

\begin{theorem}\label{thm:main}
 For every \(\varepsilon\in(0,1)\) there exist a real, mean-zero,
 divergence-free datum \(u_0\in C^\infty(\T^3;\R^3)\) with
 \(\norm{u_0}_{L^2(\T^3)}=1\), a mean-zero force
 \begin{equation}
  f\in\bigcap_{0<\alpha<1}C_c^\infty((0,1);C^\alpha_\sigma(\T^3)),
 \end{equation}
 and a number \(\nu_0>0\) such that for every \(0<\nu\le\nu_0\),
 \eqref{eq:NS-main} has a unique classical solution \(u^\nu\) on \([0,1]\) with
 \begin{equation}\label{eq:main-bound}
  \sup_{0<\nu\le\nu_0}\norm{u^\nu}_{L^\infty([0,1]\times\T^3)}<\infty,
  ~~ \mathcal D_\nu(u^\nu;1)\ge\frac{1-\varepsilon}{2}.
 \end{equation}
 The force has zero third component, and
 \(u^\nu\in C^{1+\beta/2,\,2+\beta}([0,1]\times\T^3)\) for every \(0<\beta<1\).
\end{theorem}

Since the initial kinetic energy is \(1/2\), the lower bound in
\eqref{eq:main-bound} represents a fraction \(1-\varepsilon\) of that energy. This lower bound is obtained from the loss of the unforced vertical kinetic energy.
For the same initial datum and force,
\(\liminf_{\nu\downarrow0}\mathcal D_\nu(u^\nu;1)
\ge (1-\varepsilon)/2>0\).
Thus \eqref{eq:anomalous-dissipation} holds with \(T=1\). This gives an
affirmative answer to Question~2.1 of Bru\`e and De Lellis~\cite{BDL}.
Moreover, the dissipation bound holds for every sufficiently small
positive viscosity, rather than merely along a sequence of viscosities
tending to zero.

\subsection{Proof strategy and main ideas}

The construction uses the two-and-a-half-dimensional ansatz. Write
\(\mathbf x=(x_1,x_2,x_3)\) and \(x=(x_1,x_2)\), and set
\begin{equation}\label{eq:embedding}
 u^\nu(t,\mathbf x):=(v_1^\nu(t,x),v_2^\nu(t,x),\theta^\nu(t,x)),
 ~~ f(t,\mathbf x):=(g_1(t,x),g_2(t,x),0).
\end{equation}
With pressure independent of \(x_3\), \eqref{eq:NS-main} reduces to
the two-dimensional Navier--Stokes equations for \(v^\nu\) with force \(g\)
and the advection--diffusion equation
\begin{equation}\label{eq:scalar-main}
\left\{
\begin{aligned}
 &\partial_t\theta^\nu+v^\nu\cdot\nabla\theta^\nu=\nu\Delta\theta^\nu,\\
 & \theta^\nu(0)=\theta_0.
 \end{aligned}
 \right.
\end{equation}
This reduction has been used in earlier constructions of anomalous
dissipation, including \cite{BDL,BCCDS, JS}. We take \(v^\nu(0)=0\) and choose a smooth scalar
datum \(\theta_0\) with unit \(L^2\) norm. The scalar energy identity gives
\begin{equation}\label{eq:scalar-energy}
 D^\nu_\theta(t):=\nu\int_0^t\norm{\nabla\theta^\nu(s)}_2^2\dd s
     =\frac12\bigl(\norm{\theta_0}_2^2-\norm{\theta^\nu(t)}_2^2\bigr).
\end{equation}
Since \(D^\nu_\theta(t)\) is the vertical contribution to
\(\mathcal D_\nu(u^\nu;t)\), it suffices to make the terminal scalar
energy small.

Anomalous dissipation for prescribed incompressible drifts has been
established through several mixing mechanisms. Drivas, Elgindi, Iyer,
and Jeong~\cite{DEIJ} constructed examples of anomalous scalar dissipation,
and Colombo, Crippa, and Sorella~\cite{CCS} developed constructions
approaching the Obukhov--Corrsin regularity threshold. Elgindi and
Liss~\cite{EL} constructed a divergence-free drift, smooth in time with
values in every spatial \(C^\alpha\) class for \(0<\alpha<1\), exhibiting
anomalous scalar dissipation for every nonzero smooth mean-zero initial
datum. Armstrong and Vicol~\cite{AV} used multiscale homogenization, while Johansson and
Sorella~\cite{JS} obtained autonomous planar examples through spontaneous
stochasticity. Hess-Childs and Rowan~\cite{HCR} constructed universal total
dissipators, and Liss, Luan, and Tan~\cite{LLT} treated prescribed concave
non-Osgood moduli of continuity. In the present problem, the transporting
drift must also satisfy the horizontal Navier--Stokes equation with the
same force at each viscosity.

The main difficulty is the velocity remaining after a mixing pulse.
Even when the corresponding inviscid control returns to zero, its
viscous response generally has a nonzero terminal value. These residual
velocities enter subsequent stages and alter the scalar transport.
We suppress them by imposing vanishing time moments on the pulse
controls while preserving their inviscid flow maps.

More precisely, we construct mixing maps from translated and rotated
shear commutators. The controls take values in a fixed Laplacian
eigenspace on which the projected quadratic term vanishes. After
realizing the desired map, we add single-shear controls whose time-one flow
maps are identities and whose time moments cancel those of the original
control. For a pulse with \(M\) vanishing moments and dimensionless
viscosity \(\mu\), the residual velocity at the end of the pulse is \(O(\mu^{M+1})\).
The integrated spatial derivative bounds can be chosen independently
of \(M\), which allows the cancellation order to dominate the accumulation
of errors across stages.

We then place rescaled copies of these pulses at increasing spatial
frequencies, each followed by an unforced interval. One force is defined
over the entire schedule. Each sufficiently small viscosity determines a
final stage. The pulses up to that stage have small dimensionless
viscosities. A quantitative stability estimate compares the true scalar
with a comparison scalar transported by isolated pulse responses and
evolved by heat flow between pulses.

The scalar estimate relies on phase averaging. Random translations and
two orientations yield a uniform negative-moment estimate for the
transposed inverse derivatives of the mixing maps. A separate translation
of each complete pulse eliminates cross terms between distinct input
Fourier modes. This produces an exact recursion for the expected Fourier
energies. A negative-power frequency weight controls the scalar energy
discarded at each stage, and the final heat interval damps the retained
energy. Randomly translated shear models and their mixing properties have
been studied in~\cite{BCZG}, while shear-based enhanced dissipation appears
in~\cite{ELM,Melzi}. The phase-selection argument for prescribed scalar
drifts in~\cite[Section~4.4]{LLT} motivates our viscosity-uniform estimate
for the isolated pulse responses.

Finally, all stages are defined on one probability space. A summable
bound on the expected suprema of the discarded norms over viscosity ranges
allows us to select a single sequence of phases. The resulting
deterministic force yields the dissipation bound for every sufficiently
small positive viscosity. We also show in \Cref{prop:horizontal} that the
horizontal velocities converge to an explicit forced Euler flow in every
spatial \(C^\alpha\) norm with \(0<\alpha<1\), uniformly in time, and that
their viscous dissipation vanishes.

\subsubsection*{The probabilistic construction}

The starting field is the steady shear
\(U_1(x):=(2\pi)^{-1}(\sin(2\pi x_2),0)\).
Rotation and reversal give the other reference shears used in the pulse.
Applying \(H\), then \(V\), then \(H^{-1}\), and finally \(V^{-1}\)
gives the deterministic commutator \(F\) in \eqref{eq:commutator}.
For each copy of \(F\), we then draw an independent spatial translation
and choose between the two orientations \(F\) and \(\mathcal J F\mathcal J^{-1}\).
At each step, the translation makes the point of evaluation of the
derivative uniform on the torus. The average over position and orientation gives a
positive mean logarithmic stretch of the transposed inverse derivative
in every direction.

Each block also has an independent translation of the whole pulse.
Integration over that translation cancels cross terms between distinct
Fourier inputs and gives the recursion for expected Fourier energies in
\eqref{eq:energy-recursion}. The Brownian motion used for a diffusive
pulse is integrated out in the stochastic-characteristic formula
\eqref{eq:stochastic-representation}. For fixed phases that expectation
is the solution operator for the scalar equation with diffusion.

The full phase sequence follows a product law
\(\omega=(\omega_j)_{j\ge1}\). For each viscosity, we project the scalar
onto the admissible Fourier region after every pulse. The expected
squared norm discarded at stage \(j\) decays geometrically. A bound for
the viscosity derivative upgrades this estimate to a summable bound
for the expected supremum of the discarded norm on the viscosity range
relevant to stage \(j\). We fix a single realization \(\omega_*\) for
which the sum of these suprema is small. For each sufficiently small
\(\nu\), the band containing \(\nu\) then determines the final quiet
interval, while the phases and the force remain unchanged
(\cref{fig:probabilistic-method}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  phase node/.style={diagram box,text width=3.06cm,minimum height=16mm,inner xsep=3pt},
  arrow/.style={diagram arrow}
]
 \node[phase node] (steady) at (0,0)
   {\textbf{Steady shears}\\Compose to form \(F\)};
 \node[phase node] (sample) at (3.77,0)
   {\textbf{Random phases}\\Shifts and rotations};
 \node[phase node] (avg) at (7.54,0)
   {\textbf{Average energy}\\
    Uniform leakage sum};
 \node[phase node,diagram focus,inner xsep=3pt] (fix) at (11.31,0)
   {\textbf{Fix the force}\\
    Fix \(\omega_*\)\ once};
 \draw[arrow] (steady.east) -- (sample.west);
 \draw[arrow] (sample.east) -- (avg.west);
 \draw[arrow] (avg.east) -- (fix.west);
\end{tikzpicture}
\caption{Selection of one common force. The expected sum of the
viscosity-uniform leakage bounds is small, so one sequence of phases
works in every sufficiently small viscosity band.}
\label{fig:probabilistic-method}
\end{figure}

\subsection{Organization and notation}

\Cref{sec:controls,sec:fourier} construct the moment-cancelled pulses
and establish their Fourier contraction estimate. \Cref{sec:force}
assembles the common force and proves classical solvability through the
accumulation time. \Cref{sec:comparison,sec:horizontal} compare the true
and isolated-pulse dynamics and establish the horizontal inviscid limit.
\Cref{sec:iteration} completes the Fourier-energy iteration and selects
the fixed phases for all sufficiently small viscosities.
\Cref{tab:notation} lists the main symbols.

Spatial norms without an indicated domain are on \(\T^2\).
We write \(H^s\) for the periodic \(L^2\) Sobolev space of order \(s\)
and \(\mathcal P\) for the orthogonal projection onto periodic
divergence-free fields. The \(C^a\) norm for an integer \(a\ge0\) includes
all spatial derivatives through order \(a\). For a matrix-valued field, the \(L^\infty\) norm is taken with respect
to the Euclidean operator norm, so
\(\norm{Db}_{L^\infty}\le\norm{b}_{C^1}\) with our convention. Constants in
uniform estimates can depend on the fixed construction parameters.
Bounds for a fixed \(\nu>0\) are explicitly allowed to depend on \(\nu\). For \(\ell\in\mathbb Z^2\), our Fourier convention is
\begin{equation}\label{eq:fourier-convention}
 e_\ell(x):=e^{2\pi i\ell\cdot x},~~
 \widehat h(\ell):=\int_{\T^2} h(x)\overline{e_\ell(x)}\dd x,~~
 \Delta e_\ell=-4\pi^2|\ell|^2 e_\ell .
\end{equation}
Phase averages on \(\T^2\) use normalized Lebesgue measure, and
averages over two orientations use equal weights.

\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Notation & Meaning \\
\midrule
\(e_\ell,\ \widehat h(\ell)\) & Fourier mode and coefficient, as in
   \eqref{eq:fourier-convention}. \\
\(b_\lambda,\ B_{\mu,\lambda}\) & Unit-time control and its damped
   response for block parameter \(\lambda\) and dimensionless
   viscosity \(\mu\). \\
\(q,\ \sigma,\ M\) & Stage frequency ratio, negative-weight exponent,
   and number of vanishing time moments. \\
\(k_j,\ \delta_j,\ \eta_j\) & Cell frequency, forced-pulse duration and
   quiet duration of stage \(j\). \\
\(I_j,\ J_j,\ T_N,\ T_*\) & Forced and quiet intervals of stage \(j\),
   end of stage \(N\), and accumulation time. \\
\(\omega=(\omega_j)_{j\ge1},\ \E_\omega\) & Full sequence of block
   parameters and averaging over its product law. \\
\(\nu^{(N)},\ \mu_j^\nu\) & Viscosity matched to stage \(N\) and
   \(4\pi^2\nu k_j^2\delta_j\) on pulse \(j\). \\
\(v_\omega^\nu,\ \bar v_\omega^\nu,\ v_\omega^0\) & Horizontal
   Navier--Stokes velocity, comparison drift, and Euler limit. \\
\(\theta_\omega^\nu,\ \bar\theta_\omega^\nu\) & Scalars transported by
   the true velocity and the comparison drift, respectively. \\
\(W_k,\ \Gamma_j\) & Fourier weight at cell frequency \(k\) and
   high-frequency set of stage \(j\), defined in
   \cref{eq:weights,eq:iteration-weight}. \\
\(T_{j,\lambda}^\nu,\ K_j^\nu,\ H_j^\nu\) & Pulse operator, averaged
   Fourier kernel, and heat operator on the quiet interval. \\
\bottomrule
\end{tabularx}
\caption{Frequently used notation.}
\label{tab:notation}
\end{table}

\FloatBarrier

\subsection*{Statement on AI usage}

The authors developed the overall strategy and mathematical framework of
this paper.

ChatGPT assisted with the probabilistic construction, particularly with
phase averaging in the Fourier-energy recursion and the viscosity-uniform
selection of a single phase sequence for the viscosity-independent force.
It also assisted with revisions to the exposition. The authors have carefully reviewed the manuscript and take full responsibility for all of its content, arguments, and conclusions.

\section{Shear commutators and time-moment cancellation}\label{sec:controls}

Two steady shear flows generate a commutator whose translated and rotated
copies give a negative-moment estimate for the transposed inverse
derivatives. Time controls with vanishing moments realize these same maps
and make the viscous residual small at the end of each pulse.

\subsection{Stretching in all directions}

On \(\T^2\) define the two shears and their commutator by
\begin{align}
 H(x_1,x_2)&:=\bigl(x_1+(2\pi)^{-1}\sin(2\pi x_2),x_2\bigr),\notag\\
 V(x_1,x_2)&:=\bigl(x_1,x_2+(2\pi)^{-1}\sin(2\pi x_1)\bigr),\notag\\
 F&:=V^{-1}\circ H^{-1}\circ V\circ H . \label{eq:commutator}
\end{align}
These maps preserve area and are isotopic to the identity. Let
\(\mathcal J:=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
be the quarter-turn, which also acts on \(\T^2\). Let \(\iota\in\{0,1\}\)
index the orientation, with \(\iota=0\) for \(F\) and \(\iota=1\) for
its quarter-turn conjugate. For \(z\in\T^2\), define
\[
 \tau_z(x):=x+z,~~
 G_{\iota,z}:=\tau_z\circ\mathcal J^\iota\circ F
                       \circ\mathcal J^{-\iota}\circ\tau_{-z}.
\]
The chain rule gives
\[
 D(G_{\iota,z}^{-1})(x)^{\mathsf T}
 =\mathcal J^\iota D(F^{-1})\bigl(\mathcal J^{-\iota}(x-z)\bigr)^{\mathsf T}
             \mathcal J^{-\iota}.
\]
For fixed \(x\), choose \(\iota\) and \(z\) independently and uniformly
from \(\{0,1\}\) and \(\T^2\), respectively. For either value of \(\iota\),
the point \(Z:=\mathcal J^{-\iota}(x-z)\) is uniform on \(\T^2\).
Thus one can sample the transposed derivative by choosing \(\iota\)
and \(Z\) independently and forming the matrix
\begin{equation}\label{eq:matrix-law}
 Q:=\mathcal J^\iota A\mathcal J^{-\iota},~~
 A:=D(F^{-1})(Z)^{\mathsf T}.
\end{equation}

\Needspace{4\baselineskip}
The derivative products contract a negative moment, as quantified below.

\begin{lemma}\label[lemma]{lem:negative}
 Fix an integer \(q\ge3\). There exist \(\sigma\in(0,1)\) and an integer
 \(L\ge1\) such that independent copies \(Q_1,\ldots,Q_L\) of
 the matrix \(Q\) in \eqref{eq:matrix-law} satisfy
 \begin{equation}
  \sup_{|e|=1}\E|Q_L\cdots Q_1 e|^{-\sigma}
                  \le (128q^\sigma)^{-1}.
 \end{equation}
\end{lemma}

\begin{proof}
 Since \(\det A=1\), the vectors \(Ae,A\mathcal Je\) span a parallelogram
 of area one for every unit vector \(e\).
 Thus \(|Ae||A\mathcal Je|\ge1\) and
 \begin{equation}\label{eq:log-stretch}
  \E_\iota\log|\mathcal J^\iota A\mathcal J^{-\iota}e|
  =\tfrac12\log(|Ae||A\mathcal Je|)\ge0 .
 \end{equation}
 Equality holds precisely when \(Ae\) and \(A\mathcal Je\) are orthogonal, or
 equivalently when \(e\) is an eigenvector of \(A^{\mathsf T}A\).
 To find two matrices with different eigenlines, evaluate \(DF\) at
 \(p_0:=(0,0)\) and \(p_1:=(1/2,0)\), which are fixed by both \(H\) and \(V\).
 For \(i\in\{0,1\}\), put \(b_i:=(-1)^i\). Then
 \[
  DH(p_i)=\begin{pmatrix}1&1\\0&1\end{pmatrix},~~
  DV(p_i)=\begin{pmatrix}1&0\\b_i&1\end{pmatrix}.
 \]
 The chain rule at \(p_i\) gives
 \[
  DF(p_i)=DV(p_i)^{-1}DH(p_i)^{-1}DV(p_i)DH(p_i)
   =\begin{pmatrix}1-b_i&-b_i\\b_i^2&1+b_i+b_i^2\end{pmatrix}.
 \]
 Hence
 \[
  C_0:=DF(p_0)=\begin{pmatrix}0&-1\\1&3\end{pmatrix},~~
  C_1:=DF(p_1)=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
 \]
 At \(Z=p_i\) one has \(A=C_i^{-\mathsf T}\). The resulting matrices
 \(A^{\mathsf T}A\) are
 \[
  (C_0^{-\mathsf T})^{\mathsf T}C_0^{-\mathsf T}
  =\begin{pmatrix}10&-3\\-3&1\end{pmatrix},~~
  (C_1^{-\mathsf T})^{\mathsf T}C_1^{-\mathsf T}
  =\begin{pmatrix}2&-3\\-3&5\end{pmatrix}.
 \]
 Their products in the two orders have upper-right entries \(-45\)
 and \(-9\), so the matrices do not commute. Two symmetric \(2\times2\)
 matrices sharing an eigenline also share its orthogonal complement and
 commute. Thus for each unit \(e\), \eqref{eq:log-stretch} is strict at
 one of \(p_0,p_1\) and, by continuity, on an open neighborhood of that
 point. Consequently
 \(\E\log|Qe|>0\) for every unit \(e\). Continuity and compactness give
 \[
  \inf_{|e|=1}\E\log|Qe|=:d>0 .
 \]
 Both \(Q\) and \(Q^{-1}\) are uniformly bounded, so
 \(Y_e:=\log|Qe|\) is bounded uniformly in \(e\).
 Taylor's formula gives, for sufficiently small \(\sigma\in(0,1)\),
 \[
  \sup_{|e|=1}\E e^{-\sigma Y_e}\le1-\sigma d+C\sigma^2=:r<1 .
 \]
 Condition successively on the preceding matrices, normalizing the current
 vector at each step. The resulting negative moment is at most \(r^L\).
 Taking \(L\) sufficiently large proves \Cref{lem:negative}.
\end{proof}

Take independent copies \((\iota_i,z_i)\), \(1\le i\le L\), of the
orientation and translation above. Define
\begin{equation}\label{eq:block-parameters}
 \begin{aligned}
  \boldsymbol\zeta&:=((\iota_1,z_1),\ldots,(\iota_L,z_L)),~~
  \mathcal A:=\bigl(\{0,1\}\times\T^2\bigr)^L\times\T^2,\\
  \lambda&:=(\boldsymbol\zeta,z_0)\in\mathcal A,~~
  \mathcal F_{\boldsymbol\zeta}:=G_{\iota_L,z_L}\circ\cdots\circ G_{\iota_1,z_1},
       ~~
  \Phi_\lambda:=\tau_{z_0}\circ\mathcal F_{\boldsymbol\zeta}\circ\tau_{-z_0}.
 \end{aligned}
\end{equation}
Here \(z_0\) is a further independent uniform translation of the entire
block. To compute the derivative of the inverse composition at \(x\),
put \(x_L:=x\) and \(x_{i-1}:=G_{\iota_i,z_i}^{-1}(x_i)\).
Set \(A_i:=D(G_{\iota_i,z_i}^{-1})(x_i)^{\mathsf T}\).
The point \(x_i\) is fixed once the parameters of index \(>i\) are given.
Conditional on those parameters, \(\iota_i\) is still uniform on
\(\{0,1\}\), and \(Z_i:=\mathcal J^{-\iota_i}(x_i-z_i)\) is uniform on
\(\T^2\) for either orientation. Thus \(A_i\) is sampled by
\eqref{eq:matrix-law} with \((\iota,Z)=(\iota_i,Z_i)\), independently of the
later parameters. Consequently \(A_1,\ldots,A_L\) are independent copies
of \(Q\), and the chain rule gives
\(D(\mathcal F_{\boldsymbol\zeta}^{-1})(x)^{\mathsf T}=A_L\cdots A_1\).
The resulting bound from \Cref{lem:negative} is uniform in \(x\), so
translating by \(z_0\) and averaging gives
\begin{equation}\label{eq:map-negative}
 \sup_{x\in\T^2,\ |e|=1}\E_\lambda
              |D\Phi_\lambda^{-1}(x)^{\mathsf T}e|^{-\sigma}
              \le (128q^\sigma)^{-1}.
\end{equation}
The maps and their inverses have uniform bounds on spatial derivatives of every positive order, since \(L\) is fixed.

\subsection{Realizing the maps with vanishing moments}

Define the ordered basis \(E_1,E_2,E_3,E_4\) and its span by
\begin{equation}\label{eq:eigenspace}
 \begin{gathered}
 (E_1,E_2,E_3,E_4):=
 \bigl((\sin(2\pi x_2),0),(\cos(2\pi x_2),0),
        (0,\sin(2\pi x_1)),(0,\cos(2\pi x_1))\bigr),\\
 \mathcal E:=\operatorname{span}_{\R}\{E_1,E_2,E_3,E_4\}.
 \end{gathered}
\end{equation}
Each \(b\in\mathcal E\) has mean zero, is divergence free, and
satisfies \(\Delta b=-4\pi^2b\). It also satisfies
\begin{equation}\label{eq:exact-gradient}
 \mathcal P(b\cdot\nabla b)=0 .
\end{equation}
Indeed, writing \(b=(a(x_2),c(x_1))\) gives
\(\curl(b\cdot\nabla b)=ac''-ca''=0\), since
\(a''=-4\pi^2a\) and \(c''=-4\pi^2c\). The nonlinear term has zero
mean by integration by parts. By the Fourier decomposition, a periodic
curl-free field of mean zero is a periodic gradient.

\Needspace{4\baselineskip}
We next impose vanishing time moments while preserving the terminal map.

\begin{lemma}\label[lemma]{lem:controls}
 For each integer \(M\ge1\) there are controls
 \(b_\lambda\in C_c^\infty((0,1);\mathcal E)\) whose time-one flow maps are
 \(\Phi_\lambda\). They satisfy
 \begin{equation}\label{eq:vanishing-moments}
  \int_0^1 s^r b_\lambda(s,\cdot)\dd s=0, ~~ r=0,\ldots,M-1 .
 \end{equation}
 For every integer \(a\ge0\), there exists \(S_a\), independent of \(M\),
 such that
 \begin{equation}\label{eq:control-bound}
  \sup_{\lambda\in\mathcal A}\int_0^1\norm{b_\lambda(s)}_{C^a}\dd s
   \le S_a .
 \end{equation}
 For fixed \(M\), the controls have common compact time support
 and uniform mixed derivative bounds. They depend smoothly on the
 continuous phase parameters and satisfy the translation law
 \[
  b_{(\boldsymbol\zeta,z_0)}(s,x)=b_{(\boldsymbol\zeta,0)}(s,x-z_0).
 \]
\end{lemma}

\begin{proof}
 Work first with \(z_0=0\).
 Each translated commutator is realized by four separated single-shear
 controls, whose signed time integrals give
 \((2\pi)^{-1},(2\pi)^{-1},-(2\pi)^{-1},-(2\pi)^{-1}\) in their
 respective translated directions. The four reference fields are
 \[
  U_1:=(2\pi)^{-1}E_1,~~ U_2:=(2\pi)^{-1}E_3,~~
  U_3:=-U_1,~~ U_4:=-U_2 .
 \]
 In the fixed basis of \eqref{eq:eigenspace}, the total integral of each
 coefficient is zero. Quarter-turn conjugation preserves \(\mathcal E\)
 and all zero-integral identities. It replaces a control \(b(s,x)\) by
 \(\mathcal Jb(s,\mathcal J^{-1}x)\).
 Concatenate the \(L\) chosen commutators and compress their time supports
 into \((s_c-\rho,s_c+\rho)\subset \subset(0,1/3)\).
 With disjoint nonnegative bumps \(\chi_{i,h}\) of integral one ordered
 in this interval, the main control is
 \[
  b_{\boldsymbol\zeta}^{\mathrm{main}}(s,x):=
     \sum_{i=1}^L\sum_{h=1}^4\chi_{i,h}(s)
       \mathcal J^{\iota_i}U_h\bigl(\mathcal J^{-\iota_i}(x-z_i)\bigr)
      =\sum_{d=1}^4 a_d(s)E_d(x).
 \]
 Compression does not change the terminal map or the integrated spatial
 norms. If \(M=1\), the main control already suffices, and we set
 \(\varphi_d:=0\). For \(M\ge2\), each basis coefficient has
 \(\int a_d=0\) and satisfies, uniformly in the phases,
 \[
  \left|\int_0^1 s^r a_d(s)\dd s\right|
  =\left|\int_0^1 (s^r-s_c^r)a_d(s)\dd s\right|
  \le C_M\rho,~~ 1\le r<M .
 \]

 For \(M\ge2\), choose pairwise disjoint intervals
 \(D_d\subset \subset(1/2,1)\), one for each basis coefficient.
 Add the coefficient \(\varphi_d'\) on \(D_d\), where
 \(\varphi_d\in C_c^\infty(D_d)\) is chosen so that
 \[
  \int_{D_d}s^{r-1}\varphi_d(s)\dd s
   =\frac1r\int_0^1s^r a_d(s)\dd s,~~ 1\le r<M .
 \]
 Choose a fixed nonnegative bump \(\psi_d\) in \(D_d\) that is positive
 on a subinterval. The moment equations are given by
 \[
 \begin{aligned}
  (\mathsf M_d)_{nm}&:=\int_{D_d} s^{n+m}\psi_d(s)\dd s ,
           ~~ 0\le n,m\le M-2,\\
  (\mathbf h_d)_n&:=\frac1{n+1}\int_0^1 s^{n+1} a_d(s)\dd s ,
           ~~ 0\le n\le M-2,\\
  \mathbf c_d&:=\mathsf M_d^{-1}\mathbf h_d,~~
  \varphi_d(s):=\psi_d(s)\sum_{n=0}^{M-2}(\mathbf c_d)_n s^n .
 \end{aligned}
 \]
 The moment matrix is positive definite, since its quadratic form is
 the integral of a squared polynomial against \(\psi_d\). Thus the
 equations are solvable and \(\norm{\varphi_d'}_{L^1(D_d)}\le C_M\rho\).
 Choose \(\rho\) sufficiently small that \(\sum_{d=1}^{4}\lVert \varphi'_ d \rVert_{L^{1}}\le 1\). Each correction uses only one fixed spatial vector
 field and has zero time integral, so its terminal map is the identity.
 All four corrections therefore leave \(\mathcal F_{\boldsymbol\zeta}\)
 unchanged. Integration by parts gives the cancellations in
 \eqref{eq:vanishing-moments}. The spatial bounds follow from the fixed
 basis and the \(L^1\) bounds, with \(S_a\) independent of \(M\).
 Smooth parameter dependence and the remaining bounds follow from the
 finite linear system.

 Add the global translation \(z_0\) to the entire control by setting
 \[
  b_\lambda(s,x):=b_{\boldsymbol\zeta}^{\mathrm{main}}(s,x-z_0)
                    +\sum_{d=1}^4\varphi_d'(s)E_d(x-z_0) .
 \]
 Thus the following estimate holds: \begin{equation}
  \int_{0}^{1}\lVert b_{\lambda}(s) \rVert_{C^{a}}\dd s\le \int_{0}^{1}\lVert b_{\boldsymbol\zeta}^{\text{main}}(s) \rVert_{C^{a}}\dd s+\max_{d}\lVert E_d \rVert_{C^{a}}
 \end{equation}
 Now the resulting terminal map is \(\Phi_\lambda\).
 The bounds and cancellations remain valid. The integrated spatial bounds \(S_{a}\) are independent of \(M\), whereas the time-derivative bounds and the temporal support of the controls may depend on \(M\). 
\end{proof}

\Cref{fig:controls} shows the order of the main and correction slots
before applying the global translation.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=12.9cm,y=1cm]
 \draw[diagram arrow] (-.015,0) -- (1.035,0) node[right,font=\small] {\(s\)};
 \foreach \t in {0,.333,.50,1} {
   \draw[proofgray] (\t,-.08) -- (\t,.08);
 }
 \node[diagram note,below] at (0,-.06) {\(0\)};
 \node[diagram note,below] at (.333,-.06) {\(1/3\)};
 \node[diagram note,below] at (.50,-.06) {\(1/2\)};
 \node[diagram note,below] at (1,-.06) {\(1\)};
 \foreach \t/\lab in {.040/H,.099/V,.167/H^{-1},.237/V^{-1}} {
   \draw[proofblue!50] (\t,.05) -- (\t,.27);
   \node[diagram focus,inner xsep=3pt,minimum width=6.6mm] at (\t,.49) {\(\lab\)};
 }
 \node[font=\small] at (.301,.49) {\(\cdots\)};
 \foreach \t/\idx in {.563/1,.682/2,.801/3,.920/4} {
   \draw[proofgray!60] (\t,.05) -- (\t,.27);
   \node[diagram box,minimum width=11mm] at (\t,.49) {\(\varphi'_{\idx}E_{\idx}\)};
 }
 \draw[proofblue] (.013,.83) -- (.013,.92) -- (.320,.92) -- (.320,.83);
 \draw[proofgray] (.516,.83) -- (.516,.92) -- (.968,.92) -- (.968,.83);
 \node[diagram note,above] at (.166,.94) {\(L\) shear commutators};
 \node[diagram note,above] at (.742,.94) {Moment corrections};
 \node[diagram note,below] at (.166,-.42) {Terminal map \(\mathcal F_{\boldsymbol\zeta}\)};
 \node[diagram note,below] at (.742,-.42)
   {Identity terminal map in each slot};
\end{tikzpicture}
\caption{Schematic time profile of one unshifted control. The first four
slots are shown in the reference orientation. Each commutator is translated
and may be rotated. Corrections occur after the commutators and preserve
their terminal map.}
\label{fig:controls}
\end{figure}

\subsection{The damped response}

For a dimensionless viscosity \(\mu\ge0\), let
\begin{equation}\label{eq:damped-response}
 B_{\mu,\lambda}(s):=b_\lambda(s)
       -\mu\int_0^s e^{-\mu(s-r)} b_\lambda(r)\dd r,~~ s\in [0,1] .
\end{equation}
This response takes values in \(\mathcal E\) and satisfies
\(\partial_s B_{\mu,\lambda}+\mu B_{\mu,\lambda}=\partial_s b_\lambda\),
\(B_{\mu,\lambda}(0)=0\).

\Needspace{4\baselineskip}
The following estimates control the damped response and its terminal residual.

\begin{lemma}
 For all \(\mu\ge0\), \(\lambda\in\mathcal A\) and integers \(a\ge0\),
 \begin{align}
  \int_0^1\norm{B_{\mu,\lambda}(s)}_{C^a}\dd s
   &\le 2S_a, \label{eq:B-L1}\\
  \sup_s\norm{B_{\mu,\lambda}(s)}_{C^a}
   &\le2\sup_s\norm{b_\lambda(s)}_{C^a}, \label{eq:B-sup}\\
  \sup_s\norm{B_{\mu,\lambda}(s)-b_\lambda(s)}_{C^a}
   &\le\mu S_a, \label{eq:B-small}\\
  \norm{B_{\mu,\lambda}(1)}_{C^a}&\le S_a\mu^{M+1}/M!.
       \label{eq:B-reset}
 \end{align}
\end{lemma}

\begin{proof}
 The kernel \(\mu e^{-\mu s}\) has \(L^1(0,1)\) norm at most one,
 which gives the first two bounds. Dropping the exponential factor
 and using \eqref{eq:control-bound} gives the third bound. For the last, use \(b_\lambda(1)=0\)
 and expand \(e^{\mu r}\) through order \(M-1\) in
 \(B_{\mu,\lambda}(1)=-\mu e^{-\mu}\int_0^1e^{\mu r}b_\lambda(r)\dd r\).
 The moments vanish by \eqref{eq:vanishing-moments}. The remainder bound,
 with \(e^{-\mu}e^{\mu r}\le1\), proves \eqref{eq:B-reset} for all \(\mu\ge0\).
\end{proof}

\section{Fourier contraction for a diffusive pulse}\label{sec:fourier}

The transposed derivative of the inverse map determines the leading
distribution of output frequencies from a high-frequency input.
A weighted Fourier estimate quantifies this effect, and a stochastic
representation extends the estimate to pulses with small diffusivity.

\subsection{From derivative stretching to a Fourier estimate}

Let \(\Psi\) be a smooth torus diffeomorphism isotopic to the identity.
Use the same letter for a lift \(\Psi(y)=y+w(y)\) with periodic displacement
\(w\). Changing the lift adds a constant integer vector to \(w\), which
multiplies the coefficients below by a common complex phase. For \(\xi\in\R^2\),
\(n\in\mathbb Z^2\), integer \(k\ge1\), and a threshold \(R\ge1\), set
\begin{align}
 c_n(\xi;\Psi)&:=\int_{\T^2}e^{2\pi i(\xi\cdot w(y)-n\cdot y)}\dd y,
       \label{eq:c-coefficient}\\
 W_k(\ell)&:=\min\{1,(Rk/|\ell|)^\sigma\}(\ell\ne0),
      ~~~ W_k(0):=1 .\label{eq:weights}
\end{align}

\Needspace{4\baselineskip}
Stretching of the inverse maps yields a contraction for weighted Fourier energy.

\begin{lemma}\label[lemma]{lem:fourier}
 Let \(q\ge3\) and \(\sigma\in(0,1)\) be as above. Suppose that \(\Psi\)
 is a random smooth area-preserving diffeomorphism of \(\T^2\) isotopic to
 the identity. Assume uniform bounds on its spatial derivatives and
 inverse derivatives of all positive orders, and suppose
 \begin{equation}\label{eq:moment-for-fourier}
  \sup_{|e|=1}\E\int_{\T^2}|D\Psi(y)^{\mathsf T}e|^{-\sigma}\dd y
  \le (32q^\sigma)^{-1}.
 \end{equation}
 There exists a threshold \(R\ge1\), depending only on the uniform bounds,
 \(q\), and \(\sigma\), such that for all integers \(k\ge1\) and
 \(|\ell|\ge Rk\),
 \begin{equation}\label{eq:fourier-drift}
  \E\sum_{n\in\mathbb Z^2} W_{qk}(\ell+kn)|c_n(\ell/k;\Psi)|^2
  \le\tfrac12 W_k(\ell).
 \end{equation}
 The same conclusion is valid for any increased threshold \(R\).
\end{lemma}

\begin{proof}
 Write \(c_n\) for \(c_n(\xi;\Psi)\), and put
 \[
  \xi:=\ell/k,~~ \rho:=|\xi|,~~ e:=\xi/\rho,~~
  z_n:=(\xi+n)/\rho .
 \]
 The function \(p_\xi(y):=e^{2\pi i\xi\cdot w(y)}\) is periodic with
 Fourier coefficients \(c_n\). Its modulus is one, so Parseval's identity gives
 \(\sum_n|c_n|^2=1\). For each \(f\in C_c^\infty(\R^2)\), we will use
 \begin{equation}\label{eq:semiclassical-test}
  \sum_n f(z_n)|c_n|^2
   =\int_{\T^2}f(D\Psi(y)^{\mathsf T}e)\dd y+O_f(\rho^{-1}),
 \end{equation}
 uniformly in \(\Psi\) and \(e\), with constants depending on the fixed
 derivative bounds. To prove this, set
 \(H_\xi(y):=e^{2\pi i\xi\cdot\Psi(y)}=e^{2\pi i\xi\cdot y}p_\xi(y)\).
 For \(t\in\R^2\), put \(h_t:=t/(2\pi\rho)\). Orthogonality of the
 Fourier modes of \(p_\xi\) gives
 \begin{align*}
  \sum_n e^{it\cdot z_n}|c_n|^2
   &=e^{2\pi i\xi\cdot h_t}\int_{\T^2}
       \overline{p_\xi(y)}p_\xi(y+h_t)\dd y\\
   &=\int_{\T^2}\overline{H_\xi(y)}H_\xi(y+h_t)\dd y .
 \end{align*}
 In the second integral the quasiperiodic factors of the two terms
 cancel under integer translations of \(y\). By the uniform second
 derivative bound,
 \[
  2\pi\xi\cdot(\Psi(y+h_t)-\Psi(y))
   =t\cdot D\Psi(y)^{\mathsf T}e+O(|t|^2/\rho).
 \]
 Use the Euclidean convention
 \(\widehat f_{\R^2}(t):=\int_{\R^2}f(z)e^{-it\cdot z}\dd z\).
 Fourier inversion and \(|e^{iu}-e^{iv}|\le |u-v|\) yield the following error estimate for 
 \eqref{eq:semiclassical-test}:
 \[
 \left\lvert \sum_{n} f(z_{n})\lvert c_{n}\rvert^{2}-\int_{\mathbb{T}^{2}}f(D\Psi(y)^{\mathsf{T}}e) \dd y  \right\rvert 
 \le \frac{C}{\rho} \int_{\mathbb{R}^{2}} \lvert t\rvert^{2}\lvert\widehat{f}_{\mathbb{R}^{2}}(t)\rvert\dd t 
 \]
 The constant \(C\) depends only on the uniform derivative bounds and is independent of the realization of \(\Psi\). The integral on the right-hand side is finite because \(f\in C_c^\infty(\mathbb R^2)\).

 The singular weight near zero requires a separate estimate. The
 inverse derivative bound allows us to choose \(a>0\) with
 \(|D\Psi(y)^{\mathsf T}e|\ge 4a\) uniformly. For \(|z_n|\le a\), set
 \(\phi_{\xi,n}(y):=\xi\cdot w(y)-n\cdot y\). Its gradient satisfies
 \[
  \nabla\phi_{\xi,n}
   =D\Psi(y)^{\mathsf T}\xi-(\xi+n),
  ~~ |\nabla\phi_{\xi,n}|\ge3a\rho .
 \]
 The first-order differential operator
 \[
  L_{\xi,n}:=\frac{\nabla\phi_{\xi,n}}{2\pi i|\nabla\phi_{\xi,n}|^2}
              \cdot\nabla
 \]
 leaves \(e^{2\pi i\phi_{\xi,n}}\) unchanged. Both its coefficient and the
 exponential are periodic. The vector \(\nabla\phi_{\xi,n}/\rho\)
 is bounded with all its fixed-order derivatives and has length at
 least \(3a\). Consequently,
 \[
 \left\lVert \frac{\nabla\phi_{\xi,n}}{\lvert \nabla\phi_{\xi,n} \rvert^{2}} \right\rVert_{C^{r}}\le C_{r}\rho^{-1}. 
 \] Here the constant \(C_{r}\) is uniform for all \(n\) such that \(\lvert z_n\rvert\le a\)
 . Moving \(L_{\xi,n}\) by
 integration by parts \(J\) times gives
 \(|c_n|\le C_J\rho^{-J}\).
 The condition \(|z_n|\le a\) restricts each coordinate of \(n\)
 to an interval of length at most \(2a\rho\). Since \(\rho\ge1\),
 at most \(C\rho^2\) indices contribute, giving
 \begin{equation}\label{eq:low-nonstationary}
  \sum_{|\xi+n|\le a\rho}|c_n|^2\le C_J\rho^{2-2J}.
 \end{equation}

 For \(\rho\ge R\) the ratio of output to input weights is
 \begin{equation}\label{eq:weight-ratio}
  \frac{W_{qk}(\ell+kn)}{W_k(\ell)}
      =\min\{(\rho/R)^\sigma,\ q^\sigma|z_n|^{-\sigma}\},
 \end{equation}
 with value \((\rho/R)^\sigma\) at \(z_n=0\). Split the weighted sum
 into \(|z_n|<a\), \(a\le |z_n|\le B\), and \(|z_n|>B\).
 The first region contributes at most
 \[
  C_J R^{-\sigma}\rho^{\sigma+2-2J}\le C_JR^{2-2J},~~ J\ge3,
 \]
 by \eqref{eq:low-nonstationary}. Parseval bounds the contribution
 from \(|z_n|>B\) by \(q^\sigma B^{-\sigma}\). Choose \(B\) larger
 than twice the uniform upper bound on \(|D\Psi^{\mathsf T}e|\)
 and so large that \(q^\sigma B^{-\sigma}<1/8\).

 Choose a smooth compactly supported cutoff \(\chi\) with
 \(0\le\chi\le1\), equal to one on \(a\le |z|\le B\) and zero near
 the origin. Define \(f(z):=\chi(z)|z|^{-\sigma}\) for \(z\ne0\)
 and \(f(0):=0\). The expected contribution of the middle region is
 bounded by
 \begin{align*}
  q^\sigma\E\sum_n f(z_n)|c_n|^2
  &\le q^\sigma\E\int_{\T^2}|D\Psi(y)^{\mathsf T}e|^{-\sigma}\dd y
        +C_f q^\sigma/\rho\\
  &\le 1/32+C_f q^\sigma/R,
 \end{align*}
 by \cref{eq:semiclassical-test,eq:moment-for-fourier}. After \(B\) is fixed,
 choose \(R\) so that \(C_JR^{2-2J}+C_f q^\sigma/R\le1/4\).
 The total expected ratio is at most \(1/8+1/32+1/4<1/2\),
 proving \eqref{eq:fourier-drift}. Increasing \(R\) decreases
 \eqref{eq:weight-ratio} on the smaller set of admissible inputs.
\end{proof}

\subsection{Stochastic characteristics and the physical torus}

For \(\kappa:=\mu/(4\pi^2)\), the unit-cell equation is
\begin{equation}\label{eq:cell-PDE}
 \partial_s h+B_{\mu,\lambda}(s,y)\cdot\nabla_y h
          =\kappa\Delta_y h,~~ 0\le s\le1 .
\end{equation}
For an integer \(k\ge1\), let \(T_{\mu,\lambda}^{(k)}\) denote the
time-one solution operator on the physical torus \(\T^2\) for
\begin{equation}\label{eq:physical-pulse}
 \partial_s h+k^{-1}B_{\mu,\lambda}(s,kx)\cdot\nabla_x h
                 =(\kappa/k^2)\Delta_x h .
\end{equation}
The change of variables \(y=kx\) in \eqref{eq:physical-pulse} gives
the coefficients of \eqref{eq:cell-PDE} on the lift. A physical Fourier
mode \(e_\ell(x)\) becomes \(e^{2\pi i(\ell/k)\cdot y}\), which is
generally quasiperiodic on the unit cell.

\Needspace{4\baselineskip}
The weighted Fourier contraction persists for a pulse with small diffusivity.

\begin{proposition}\label[proposition]{prop:cell}
 For the controls of \Cref{lem:controls}, there exist
 \(\mu_*\in(0,1]\) and \(R\ge1\), independent of \(k\), such that
 for \(0\le\mu\le\mu_*\) and \(|\ell|\ge Rk\),
 \begin{equation}
  \E_\lambda\sum_{m\in\mathbb Z^2}W_{qk}(m)
            \bigl|\widehat{T_{\mu,\lambda}^{(k)}e_\ell}(m)\bigr|^2
       \le\tfrac12 W_k(\ell).
 \end{equation}
\end{proposition}

\begin{proof}
 We use the backward form of the stochastic representation for
 advection--diffusion \cite[Theorem~2.7]{JS}.
 Let \(W\) be a standard two-dimensional Brownian motion, independent
 of \(\lambda\), and define the reverse-time flow on the lift by
 \begin{equation}\label{eq:stochastic-flow}
  Y_r(y):=y+\sqrt{2\kappa}\,W_r
       -\int_0^r B_{\mu,\lambda}(1-t,Y_t(y))\dd t,~~
  \Psi_{\mu,\lambda,W}:=Y_1,~~ 0\le r\le1 .
 \end{equation}
 For the unit cell, write \(T_{\mu,\lambda}:=T_{\mu,\lambda}^{(1)}\). Then
 \[
  T_{\mu,\lambda}h_0(y)=\E_W h_0(\Psi_{\mu,\lambda,W}(y)).
 \]
 For smooth periodic data, this formula follows immediately by
 applying It\^o's formula to \(h(1-r,Y_r(y))\).
 Its drift vanishes by \eqref{eq:cell-PDE}.
 The \(L^2\) formula follows by density and contraction.

 Subtracting the Brownian translation leaves an ordinary differential
 equation with a spatially smooth drift. For every continuous sample
 path, its flow preserves area, commutes with integer translations,
 and is isotopic to the identity. Spatial differentiation and
 \eqref{eq:B-L1} give uniform bounds on all positive-order derivatives
 of \(\Psi_{\mu,\lambda,W}\) and its inverse, independent of the sample
 path and of \(0\le\mu\le1\).

 Let \(Y_r^0\) solve \eqref{eq:stochastic-flow} with \(\mu=0\), so that
 \(\Psi_{0,\lambda}=\Phi_\lambda^{-1}\) is the inverse terminal flow
 of \(b_\lambda\). The bounds \(\E_W(\sup\limits_{0\leq r\leq 1}|W_r|)\le C\), \eqref{eq:B-small},
 and Gronwall's inequality give
 \[
  \sup_{\lambda}\E_W\sup_{0\le r\le 1}\sup_y|Y_r(y)-Y_r^0(y)|\le C\sqrt\mu .
 \]
 Moreover, \(DY_r\) solves \(\partial_r DY_r=-DB_{\mu,\lambda}(1-r,Y_r)DY_r\).
 The expected time integral of the difference from the corresponding
 coefficient for \(Y^0\) is at most
 \(\mu S_1+C\sqrt\mu\int_0^1\norm{B_{\mu,\lambda}(s)}_{C^2}\dd s\).
 Another application of Gronwall yields
 \begin{equation}\label{eq:flow-C1}
  \sup_\lambda\E_W
     \norm{D\Psi_{\mu,\lambda,W}-D\Psi_{0,\lambda}}_\infty
     \le C\sqrt\mu .
 \end{equation}
 These constants depend only on \(S_0,S_1,S_2\).
 The singular values of the derivative matrices are bounded uniformly
 away from zero. On the resulting range of \(|D\Psi^{\mathsf T}e|\) for
 \(|e|=1\), the function \(r\mapsto r^{-\sigma}\) is Lipschitz.
 Thus \eqref{eq:map-negative} and \eqref{eq:flow-C1} imply, for some
 \(0<\mu_*\le1\),
 \[
  \sup_{|e|=1}\E_{\lambda,W}\int_{\T^2}
  |D\Psi_{\mu,\lambda,W}(y)^{\mathsf T}e|^{-\sigma}\dd y
  \le\frac1{32q^\sigma},~~ 0\le\mu\le\mu_* .
 \]

 Apply \cref{lem:fourier} to these random maps, with one common threshold
 \(R\). For physical cell frequency \(k\), the reverse flow on the
 physical torus is \(x\mapsto k^{-1}Y_r(kx)\) modulo \(\mathbb Z^2\).
 The stochastic representation for \eqref{eq:physical-pulse} is therefore
 \begin{equation}\label{eq:stochastic-representation}
  T_{\mu,\lambda}^{(k)}h_0(x)
   =\E_W h_0\bigl(k^{-1}\Psi_{\mu,\lambda,W}(kx)\bigr).
 \end{equation}
 Writing \(\Psi_{\mu,\lambda,W}(y)=y+w(y)\), the operator sends \(e_\ell\)
 to a function with Fourier coefficients \(\E_W c_n\) at frequencies
 \(\ell+kn\), where \(c_n:=c_n(\ell/k;\Psi_{\mu,\lambda,W})\) is given by
 \eqref{eq:c-coefficient}. Jensen's inequality and \cref{lem:fourier} give
 \[
  \E_\lambda\sum_n W_{qk}(\ell+kn)|\E_Wc_n|^2
   \le\E_{\lambda,W}\sum_n W_{qk}(\ell+kn)|c_n|^2
   \le\tfrac12 W_k(\ell)
 \]
 for \(|\ell|\ge Rk\) and \(\mu\le\mu_*\).
 Thus the same Fourier contraction holds for the diffusive pulse.
\end{proof}

\section{A common force on the full time interval}\label{sec:force}

Each stage combines a pulse at a finer spatial scale with a quiet interval.
The schedule defines one common force and matches each candidate
viscosity to a particular stage. The decay of the force at fine scales permits classical solutions through the accumulation time.

\subsection{Stage schedule and matched viscosities}

Set \(q:=3\) and choose \(\sigma,L\) by \Cref{lem:negative}.
\Cref{lem:controls} provides the integrated bounds \(S_a\) independently
of the number of time moments. Fix
\begin{equation}\label{eq:M-choice}
 M\in\mathbb Z_{\ge1},~~ (2M+1)\log q>2S_1 .
\end{equation}
We now use the controls of \Cref{lem:controls} for this \(M\).
Fix \(\mu_*\) and a common threshold \(R\) by \Cref{prop:cell}. 
Constants may depend on the fixed pulse construction, including \(M\), but are independent
of the stage index, viscosity, and phase sequence. Any dependence on \(R\) or the initial
frequency \(\ell_{0}\) is stated explicitly.

Equip \(\Omega:=\mathcal A^{\mathbb N}\) with the product of the block
laws in \eqref{eq:block-parameters}, and write
\(\omega=(\omega_j)_{j\ge1}\in\Omega\). For each stage \(j\ge1\), define
the spatial frequency scale \(k_j\) of the pulse, the pulse duration
\(\delta_j\), and the duration \(\eta_j\) of the following quiet interval by
\[
 k_j:=q^j,~~
 \delta_j:=\frac{1}{32j^3},~~ \eta_j:=\frac{1}{32j^2}.
\]
The time endpoints and intervals are
\[
 \begin{aligned}
 s_1&:=0,~~ s_{j+1}:=s_j+\delta_j+\eta_j,\\[5pt]
 I_j&:=[s_j,s_j+\delta_j),~~
 J_j:=[s_j+\delta_j,s_{j+1}),\\[3pt]
 T_N&:=s_{N+1},~~
 T_*:=\sum_{j=1}^\infty(\delta_j+\eta_j).
 \end{aligned}
\]
\Cref{fig:stage-scales} shows the spatial scale of the pulse and the
timing of stage \(j\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
   x=1cm,y=1cm,
   scale mark/.style={{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]},semithick},
   stage text/.style={diagram note,font=\small}
 ]
 \node[stage text] at (1.62,1.65) {Spatial frequency \(k_j=q^j\)};
 \filldraw[fill=proofblue!10,draw=proofblue!75] (.45,.58) rectangle (2.79,1.36);
 \foreach \cellEdge in {1.23,2.01} {
   \draw[proofblue!75] (\cellEdge,.58) -- (\cellEdge,1.36);
 }
 \draw[scale mark,proofblue] (1.23,.43) -- (2.01,.43);
 \node[diagram note,below] at (1.62,.39) {Cell width \(1/k_j\)};

 \filldraw[fill=proofblue!14,draw=proofblue!75] (3.85,.58) rectangle (7.53,1.11);
 \filldraw[fill=proofgray!12,draw=proofgray!80] (7.53,.58) rectangle (13.17,1.11);
 \node[stage text] at (5.69,.845) {Pulse \(I_j\)};
 \node[stage text] at (10.35,.845) {Quiet interval \(J_j\)};
 \draw[scale mark,proofblue] (3.85,1.36) -- (7.53,1.36);
 \draw[scale mark,proofgray] (7.53,1.36) -- (13.17,1.36);
 \node[stage text,above] at (5.69,1.39) {Duration \(\delta_j\)};
 \node[stage text,above] at (10.35,1.39) {Duration \(\eta_j\)};
 \draw[diagram arrow] (3.70,.58) -- (13.67,.58) node[right,font=\small] {\(t\)};
 \foreach \boundary/\timeLabel in {3.85/s_j,7.53/{s_j+\delta_j},13.17/{s_{j+1}}} {
   \draw[proofgray] (\boundary,.48) -- (\boundary,.65);
   \node[diagram note,below] at (\boundary,.43) {\(\timeLabel\)};
 }
\end{tikzpicture}
\caption{Spatial and temporal scales of stage \(j\).
The change of variables \(y=k_jx\) gives each unit reference cell
side length \(1/k_j\) in physical coordinates. The force vanishes
on \(J_j\), whose duration is \(\eta_j=j\delta_j\).
The time intervals are drawn schematically.}
\label{fig:stage-scales}
\end{figure}

The integral test gives \(T_N\uparrow T_*<1\). For a full phase sequence
\(\omega\), define the planar force
\begin{equation}\label{eq:fixed-force}
 g_\omega(t,x):=
 \begin{cases}
  (k_j\delta_j^2)^{-1}
   (\partial_s b_{\omega_j})\bigl((t-s_j)/\delta_j,k_j x\bigr),
         & t\in I_j,\\[3pt]
  0,     & t\in J_j\text{ for some }j,\ \text{or }t\in[T_*,1].
 \end{cases}
\end{equation}
Once the phases are fixed, \eqref{eq:fixed-force} specifies one
deterministic force over all the stages.

\Needspace{4\baselineskip}
The decay of the pulses gives the following regularity for the common force.

\begin{proposition}\label[proposition]{prop:force}
 The field \(g_\omega\) is real, mean zero and divergence free.
 For every \(\omega\),
 \[
  g_\omega\in\bigcap_{0<\alpha<1}C_c^\infty((0,1);C^\alpha_\sigma(\T^2)).
 \]
 Its \(C^r_t C^\alpha_x\) bounds are uniform in \(\omega\) for each
 nonnegative integer \(r\) and \(0<\alpha<1\).
\end{proposition}

\begin{proof}
 The mean and divergence conditions follow from \(\mathcal E\).
 For every \(0<\alpha<1\) and nonnegative integer \(r\),
 \begin{equation}\label{eq:force-regularity}
  \sup_{t\in I_j}\norm{\partial_t^r g_\omega(t)}_{C^\alpha}
  \le C_{M,r,\alpha}k_j^{\alpha-1}\delta_j^{-r-2}
  \le C_{M,r,\alpha}q^{-(1-\alpha)j}j^{3r+6}.
 \end{equation}
 All time derivatives vanish near each interval endpoint. The right side
 tends to zero faster than every power of \(T_*-t\) as \(t\to T_*\)
 through the pulse intervals, since \(T_*-t\ge 1/[32(j+1)]\) there.
 Hence \(g_\omega\) is smooth in time into each \(C^\alpha_\sigma\),
 with zero time derivatives at \(T_*\). All relevant bounds are uniform
 in \(\omega\). The force vanishes near \(t=0\) and for \(t\ge T_*<1\),
 so its time support is compact in \((0,1)\).
\end{proof}

For \(\nu>0\) define the dimensionless viscosity of pulse \(j\) and
the candidate viscosity matched to stage \(N\) by
\begin{equation}\label{eq:viscosities}
 \mu_j^\nu:=4\pi^2\nu k_j^2\delta_j,~~
 \nu^{(N)}:=\frac1{4\pi^2 k_N^2\eta_N}
           =\frac{8N^2}{\pi^2 q^{2N}},~~
 \mu_{j,N}:=\mu_j^{\nu^{(N)}} .
\end{equation}
The candidate viscosities decrease strictly to zero, with successive
ratio \(q^{-2}(1+1/N)^2\in[q^{-2},1)\).
For \(j\le N\), the bounds \(N/j\le 1+N-j\le 2^{N-j}\) and \(q\ge3\) give
\begin{equation}\label{eq:all-small}
 \mu_{j,N}=q^{-2(N-j)}\frac{N^2}{j^3}
 \le \frac{(8/q^2)^{N-j}}{N}\le\frac1N.
\end{equation}
In particular, \(\mu_{N,N}=1/N\), while
\(4\pi^2\nu^{(N)} k_N^2\eta_N=1\). These two scales set the different
roles of \(I_N\) and \(J_N\) in the scalar estimate
(\cref{fig:schedule}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[proofblue!24] (0,0) rectangle (.8,.43);
 \fill[proofgray!13] (.8,0) rectangle (1.7,.43);
 \fill[proofblue!24] (2.9,0) rectangle (3.45,.43);
 \fill[proofgray!13] (3.45,0) rectangle (4.7,.43);
 \fill[proofblue!32] (4.7,0) rectangle (5.45,.43);
 \fill[proofgray!24] (5.45,0) rectangle (7.1,.43);
 \fill[proofblue!24] (7.1,0) rectangle (7.49,.43);
 \fill[proofgray!13] (7.49,0) rectangle (8.32,.43);
 \fill[proofblue!24] (8.32,0) rectangle (8.64,.43);
 \fill[proofgray!13] (8.64,0) rectangle (9.37,.43);
 \fill[proofblue!24] (10.20,0) rectangle (10.43,.43);
 \fill[proofgray!13] (10.43,0) rectangle (10.82,.43);
 \fill[proofblue!24] (10.82,0) rectangle (10.98,.43);
 \fill[proofgray!13] (10.98,0) rectangle (11.23,.43);
 \draw[diagram arrow] (-.10,0) -- (13.95,0) node[right,font=\small] {\(t\)};
 \foreach \x in {0,.8,1.7,2.9,3.45,4.7,5.45,7.1,7.49,8.32,8.64,9.37,10.2,10.43,10.82,10.98,11.23} {
   \draw[proofgray!65] (\x,0)--(\x,.43);
 }
 \draw[proofblue,semithick] (7.1,-.08)--(7.1,.55);
 \draw[proofblue,semithick] (11.52,-.08)--(11.52,.55);
 \draw[proofgray] (13.6,-.08)--(13.6,.15);
 \node[diagram note] at (.40,.23) {\(I_1\)};
 \node[diagram note] at (1.24,.23) {\(J_1\)};
 \node[diagram note] at (2.31,.23) {\(\cdots\)};
 \node[diagram note] at (3.78,.65) {Stage \(N-1\)};
 \node[diagram note] at (5.08,.23) {\(I_N\)};
 \node[diagram note] at (6.27,.23) {\(J_N\)};
 \node[diagram note] at (9.75,.23) {\(\cdots\)};
 \node[diagram note] at (11.35,.23) {\(\cdot\)};
 \node[diagram note] at (12.52,.24) {\(g_\omega=0\)};
 \node[diagram note,below] at (0,-.04) {\(0\)};
 \node[diagram note,below] at (7.1,-.04) {\(T_N\)};
 \node[diagram note,below] at (11.52,-.04) {\(T_*\)};
 \node[diagram note,below] at (13.6,-.04) {\(1\)};
 \draw[proofblue] (4.72,.53)--(4.72,.67)--(7.08,.67)--(7.08,.53);
 \node[diagram note,above] at (5.9,.70) {Stage \(N\)};
 \draw[proofgray!75] (4.70,-.03)--(4.70,-.53)--(3.44,-.84);
 \draw[proofgray!75] (5.45,-.03)--(5.45,-.49)--(8.95,-.84);
 \node[diagram focus,text width=4.2cm,minimum height=13mm]
   at (3.44,-1.52)
   {Mixing pulse of duration \(\delta_N\)\\
    \(4\pi^2\nu^{(N)}k_N^2\delta_N=1/N\)};
 \node[diagram box,text width=5.0cm,minimum height=13mm]
   at (8.95,-1.52)
   {Quiet interval of duration \(\eta_N\)\\
    \(4\pi^2\nu^{(N)}k_N^2\eta_N=1\)};
 \draw[diagram arrow] (5.84,-1.52)--(6.22,-1.52);
 \draw[proofgray!75] (3.44,-.84)--(3.44,-.87);
 \draw[proofgray!75] (8.95,-.84)--(8.95,-.87);
\end{tikzpicture}
\caption{Schematic schedule of the common force. Each stage contains a
forced pulse \(I_j\) (blue) and a quiet interval \(J_j\) (gray).
At \(\nu^{(N)}\), the dimensionless viscosities of the first \(N\)
pulses are at most \(1/N\) by \eqref{eq:all-small}. In the comparison
dynamics of \cref{sec:comparison}, heat evolution on \(J_N\) damps
frequencies of order \(k_N\). Stages after \(T_N\) belong to the same force.
Interval widths are schematic.}
\label{fig:schedule}
\end{figure}

\FloatBarrier
\Needspace{10\baselineskip}
\subsection{Classical solvability at the accumulation time}

\begin{proposition}\label[proposition]{prop:classical}
 For every \(\omega\) and \(\nu>0\), the forced 2D Navier-Stokes equation
 \begin{equation}
 \left\{
 \begin{aligned}
  &\partial_t v+v\cdot\nabla v+\nabla p=\nu\Delta v+g_\omega,\\
  &     \diver v=0,\\
 &       v(0)=0
  \end{aligned}
  \right.
 \end{equation}
 has a unique classical solution \(v_\omega^\nu\) on \([0,1]\),
 with pressure fixed by zero spatial mean. Moreover, 
 \(v_\omega^\nu\in C^{1+\beta/2,\,2+\beta}([0,1]\times\T^2)\) for every
 \(0<\beta<1\).
 
 In addition, for each smooth real \(\theta_0\), the scalar
 equation \eqref{eq:scalar-main} with this drift has a unique solution
 \(\theta_\omega^\nu\) in the same class. It satisfies
 \eqref{eq:scalar-energy} and
 \(\norm{\theta_\omega^\nu(t)}_\infty\le\norm{\theta_0}_\infty\).
\end{proposition}

\begin{proof}
 For fixed \(\nu>0\), \Cref{prop:force} and the periodic two-dimensional
 strong-solution theorem~\cite[Theorem~3.2]{Temam} give a unique
 \(v\in C([0,1];H^1)\). By the 
 Sobolev embedding, we deduce that the source
 \(g_\omega-\mathcal P(v\cdot\nabla v) \in L^\infty_tL^{2p/(p+1)}_x\) for every \(p>2\). The heat semigroup gains one derivative in \(L^p_x\)
 with integrable kernel \(t^{-1+1/(2p)}\). Thus
 \(v\in L^\infty_tW^{1,p}_x\), and the source is then in \(L^\infty_tL^p_x\).

 Parabolic \(L^p\) regularity and embedding
 \cite[Chapter~IV, Theorem~9.1 and Chapter~II, Lemma~3.3]{LSU}
 give \(v,\nabla v\in C^{\gamma/2,\gamma}\) for every \(0<\gamma<1\).
 For \(\beta<\gamma\), spatial interpolation gives \(\beta/2\)-H\"older
 continuity in time of \(v\cdot\nabla v\) in \(C^{\gamma-\beta}\).
 The Leray projection preserves the uniform spatial \(C^\gamma\) bound
 and the time H\"older bound in \(C^{\gamma-\beta}\subset L^\infty\).
 Together with \Cref{prop:force}, these bounds place the source in
 \(C^{\beta/2,\beta}\).
 Schauder theory~\cite[Chapters~IV--V]{Lieberman1996} now gives the
 claimed regularity for \(v\) and for the scalar with this drift.
 These linear estimates apply in periodic charts, including at the
 accumulation time, because the initial data are smooth and the
 coefficients and sources have the required regularity there. The pressure is recovered
 from \(-\Delta p=\diver(v\cdot\nabla v)\) with zero mean.
 Scalar uniqueness and the \(L^\infty\) bound follow from the maximum
 principle, and testing by the scalar gives \eqref{eq:scalar-energy}.
\end{proof}

\section{Comparison with isolated pulses}\label{sec:comparison}

The response to an isolated pulse is an exact horizontal solution
starting from zero. Its terminal residual controls the difference between the true and comparison
drifts. This drift estimate then bounds the difference between the
corresponding scalars.

For fixed \(\omega,\nu\), on the closure of \(I_j\), define
\begin{equation}\label{eq:isolated-pulse}
 V_j^\nu(t,x):=(k_j\delta_j)^{-1}
     B_{\mu_j^\nu,\omega_j}\bigl((t-s_j)/\delta_j,k_jx\bigr).
\end{equation}
It is the exact solution of the horizontal problem on the pulse when
started with zero velocity at \(s_j\). Indeed, its projected quadratic
term is zero by \eqref{eq:exact-gradient}. The Laplacian of its
spatial profile is \(-4\pi^2 k_j^2\) times the profile, so the
projected equation reduces to the damped response equation of
\eqref{eq:damped-response}. Define
\[
 A_j^\nu:=\norm{v_\omega^\nu(s_j)}_2,~~
 r_j^\nu:=\norm{V_j^\nu(s_j+\delta_j)}_2.
\]

\Needspace{4\baselineskip}
\Cref{lem:reset} controls the accumulation of velocity residuals from successive pulses.

\begin{lemma}\label[lemma]{lem:reset}
 There exists \(C_M>0\), depending only on the fixed construction
 parameters, such that for every \(\omega\in\Omega\), every integer
 \(j\ge1\), and every \(\nu>0\), the following bounds hold.
 \begin{align}
   \sup_{t\in I_j}\norm{v_\omega^\nu(t)-V_j^\nu(t)}_2
                  &\le e^{2S_1} A_j^\nu,\label{eq:stage-error}\\
   A_{j+1}^\nu\ \le\ \sup_{t\in J_j}\norm{v_\omega^\nu(t)}_2
                  &\le C_M\nu^{M+1}k_j^{2M+1}\delta_j^M.
                    \label{eq:global-reset}
 \end{align}
\end{lemma}

\begin{proof}
 \Cref{eq:B-L1,eq:B-reset} imply
 \begin{equation}\label{eq:pulse-reset}
  \int_{I_j}\norm{\nabla V_j^\nu}_{L^\infty_x}\dd t\le2S_1,
  ~~ r_j^\nu\le C_M\nu^{M+1}k_j^{2M+1}\delta_j^M .
 \end{equation}
 On \(I_j\), the difference \(e:=v_\omega^\nu-V_j^\nu\) solves
 \begin{align*}
 \left\{
 \begin{aligned}
  &\partial_t e+v_\omega^\nu\cdot\nabla e+e\cdot\nabla V_j^\nu+\nabla p_e=\nu\Delta e,\\[3pt]
 & e(s_j)=v_\omega^\nu(s_j)
  \end{aligned}
 \right.
 \end{align*}
 Here \(p_e\) is the pressure difference.  Gronwall's inequality gives \eqref{eq:stage-error}.
 On \(J_j\), the force is zero and the true kinetic energy is nonincreasing.
Continuity at the endpoints of \(J_j\) gives
 \begin{equation}\label{eq:reset-recursion}
  A_{j+1}^\nu\le\sup_{t\in J_j}\norm{v_\omega^\nu(t)}_2
                \le e^{2S_1} A_j^\nu+r_j^\nu,~~ A_1^\nu=0 .
 \end{equation}

 For \(i=j-a\), the ratio of the power factors in \eqref{eq:pulse-reset} is
 \[
  \frac{k_i^{2M+1}\delta_i^M}{k_j^{2M+1}\delta_j^M}
  =q^{-(2M+1)a}(j/i)^{3M}
  \le q^{-(2M+1)a}(1+a)^{3M}.
 \]
 The condition \eqref{eq:M-choice} makes the series from iterating
 \eqref{eq:reset-recursion} summable with the factors \(e^{2S_1 a}\).
 Consequently \eqref{eq:global-reset} holds.
\end{proof}

On every finite-stage interval \([0,T_N]\), use the comparison drift
\[
 \bar v_\omega^\nu(t,x):=
 \begin{cases}
   V_j^\nu(t,x),&t\in I_j,~~ j\le N,\\[3pt]
   0,&t\in J_j,~~ j\le N,\ \text{or }t=T_N.
 \end{cases}
\]
The definitions for different \(N\) agree up to endpoint values,
which are immaterial to scalar evolution. In the comparison equation
each \(I_j\) starts with an isolated velocity response and each \(J_j\)
evolves the scalar by pure heat flow. In the true equation the velocity
evolves continuously through the whole construction. On \([0,T_N]\)
let \(\bar\theta_\omega^\nu\) denote the solution of
\eqref{eq:scalar-main} with drift \(\bar v_\omega^\nu\) and
the same \(\theta_0\) as \(\theta_\omega^\nu\). Solve on each
interval with the preceding terminal value as initial data.
The scalar is continuous at the junctions. Adding the interval energy
identities gives the energy identity on \([0,T_N]\); the maximum principle
on each interval propagates the \(L^\infty\) bound.

Using \cref{eq:stage-error,eq:global-reset}, with constants enlarged
for adjacent indices, gives
\begin{align*}
 \int_0^{T_N}\norm{v_\omega^\nu-\bar v_\omega^\nu}_2^2\dd t
 &\le C_M\nu^{2M+2}\sum_{j=1}^N(\delta_j+\eta_j)
                 k_j^{4M+2}\delta_j^{2M}\\
 &\le C_M\nu^{2M+2} k_N^{4M+2}\delta_N^{2M}\eta_N .
\end{align*}
For the last inequality, divide the \(j\)-th summand by the \(N\)-th one.
It is bounded by a constant times
\(q^{-(4M+2)(N-j)}(1+N-j)^{6M+2}\), which is summable uniformly in \(N\).
Since the preceding bound divided by \(\nu\) is increasing in \(\nu\), substituting \eqref{eq:viscosities} gives
\begin{equation}\label{eq:diagonal-error}
 \frac1\nu\int_0^{T_N}
    \norm{v_\omega^\nu-\bar v_\omega^\nu}_2^2\dd t
 \le C_M(\delta_N/\eta_N)^{2M}=C_M N^{-2M},
 ~~ 0<\nu\le\nu^{(N)}.
\end{equation}

\Needspace{4\baselineskip}
The advection--diffusion stability estimate transfers the scalar bounds to the true drift.

\begin{proposition}\label[proposition]{prop:transfer}
 For every smooth \(\theta_0\), every \(N\ge1\), and
 \(0<\nu\le\nu^{(N)}\), the scalars satisfy
 \begin{equation}\label{eq:scalar-transfer}
  \sup_{0\le t\le T_N}
  \norm{\theta_\omega^\nu(t)-
                   \bar\theta_\omega^\nu(t)}_2
  \le C_M\norm{\theta_0}_\infty N^{-M}.
 \end{equation}
 If \(\norm{\theta_0}_2=1\), the absolute difference of their viscous
 dissipations on \([0,T_N]\) obeys the same bound.
\end{proposition}

\begin{proof}
 Set \(M_0:=\norm{\theta_0}_\infty\). On \([0,T_N]\) both drifts belong
 to \(L^\infty\) and are divergence free, so the bounded-drift theory
 \cite[Proposition~2.1]{JS} applies also to the drift with jumps.
 The scalars share the same initial datum and diffusivity.
 The stability estimate of \cite[Lemma~2.2]{JS}, extended to \(T_N\)
 by continuity in \(L^2\), and \eqref{eq:diagonal-error} give
 \[
  \sup_{t\le T_N}\norm{\theta_\omega^\nu(t)
                       -\bar\theta_\omega^\nu(t)}_2^2
   \le\frac{M_0^2}{\nu}\int_0^{T_N}
                  \norm{v_\omega^\nu-\bar v_\omega^\nu}_2^2\dd t
   \le C_MM_0^2N^{-2M}.
 \]
 Taking square roots proves \eqref{eq:scalar-transfer}.
 If \(\norm{\theta_0}_2=1\), both scalars satisfy the exact energy identity
 and have \(L^2\) norm at most one. Thus the absolute difference of the
 scalar dissipations is at most their terminal \(L^2\) distance.
\end{proof}

\section{Uniform velocity bounds and the horizontal inviscid limit}\label{sec:horizontal}

The pulse comparison gives horizontal velocity bounds up to the matched
stage. Estimates in terms of the force itself control the remaining
interval. Together they yield uniform convergence to the explicit Euler
field and vanishing horizontal viscous dissipation.

Define the horizontal Euler field by
\begin{equation}\label{eq:horizontal-limit}
 v^0_\omega(t,x):=
 \begin{cases}
  (k_j\delta_j)^{-1}b_{\omega_j}\bigl((t-s_j)/\delta_j,k_jx\bigr),
                    &t\in I_j,\\[3pt]
  0,                &t\in J_j\text{ for some }j,\ \text{or }t\in[T_*,1].
 \end{cases}
\end{equation}

\Cref{fig:shear-velocity} shows the spatial profiles used within a pulse
and the zero comparison drift on the following quiet interval.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[
  shear cell/.style={draw=proofgray!70,fill=proofblue!4},
  shear vector/.style={-{Stealth[length=1.18mm]},line width=.45pt,draw=proofblue},
  axis mark/.style={draw=proofgray!85,line width=.4pt}
]
 \node[diagram note] at (3.2,3.48) {Reference profiles within \(I_j\)};
 \node[diagram note] at (10,3.48) {Quiet interval \(J_j\)};

 \begin{scope}[shift={(.67,.86)},x=2.21cm,y=2.21cm]
  \draw[shear cell] (0,0) rectangle (1,1);
  \draw[proofgray!45,densely dashed] (0,.5) -- (1,.5);
  \foreach \p in {.10,.22,.34,.44,.56,.66,.78,.90} {
   \pgfmathsetmacro{\share}{.108*sin(360*\p)}
   \foreach \position in {.19,.50,.81} {
    \draw[shear vector] ({\position-\share},\p) -- ({\position+\share},\p);
   }
  }
  \node[diagram note,left,inner sep=2pt] at (0,.94) {\(y_2\)};
  \node[diagram note,right,inner sep=2pt] at (1,.07) {\(y_1\)};
 \end{scope}
 \node[diagram note] at (1.77,.56) {Horizontal shear \(U_1\)};

 \begin{scope}[shift={(3.57,.86)},x=2.21cm,y=2.21cm]
  \draw[shear cell] (0,0) rectangle (1,1);
  \draw[proofgray!45,densely dashed] (.5,0) -- (.5,1);
  \foreach \p in {.10,.22,.34,.44,.56,.66,.78,.90} {
   \pgfmathsetmacro{\share}{.108*sin(360*\p)}
   \foreach \position in {.19,.50,.81} {
    \draw[shear vector] (\p,{\position-\share}) -- (\p,{\position+\share});
   }
  }
 \end{scope}
 \node[diagram note] at (4.67,.56) {Vertical shear \(U_2\)};

 \begin{scope}[shift={(8.90,.86)},x=2.21cm,y=2.21cm]
  \draw[shear cell,fill=proofgray!5] (0,0) rectangle (1,1);
  \node[font=\small,text=proofgray] at (.5,.5) {\(\mathbf 0\)};
 \end{scope}
 \node[diagram note] at (10,.56) {\(v_\omega^0=\bar v_\omega^\nu=0\)};

 \fill[proofblue!24] (.18,-.13) rectangle (6.23,.11);
 \fill[proofgray!17] (6.23,-.13) rectangle (13.52,.11);
 \draw[diagram arrow] (.04,-.13) -- (13.74,-.13) node[right,font=\small] {\(t\)};
 \foreach \t in {.18,6.23,13.52} {
   \draw[axis mark] (\t,-.21) -- (\t,.11);
 }
 \node[diagram note,below] at (.18,-.19) {\(s_j\)};
 \node[diagram note,below] at (6.23,-.19) {\(s_j+\delta_j\)};
 \node[diagram note,below] at (13.52,-.19) {\(s_{j+1}\)};
\end{tikzpicture}
\caption{Spatial profiles and timing of one stage. The first two panels
show the steady shear directions in a reference cell \(y=k_jx\), with
translations and rotations set to their reference values. Arrow lengths
are proportional to \(|\sin(2\pi y_2)|\) and \(|\sin(2\pi y_1)|\),
respectively. On \(I_j\), the comparison drift is the damped pulse
\(V_j^\nu\) of \eqref{eq:isolated-pulse}. On \(J_j\), both the comparison
drift and the Euler field vanish, while the true viscous velocity
evolves without forcing.}
\label{fig:shear-velocity}
\end{figure}

\Needspace{4\baselineskip}
The horizontal velocity converges to this Euler field, and its viscous dissipation tends to zero.

\begin{proposition}\label[proposition]{prop:horizontal}
 For every \(\omega\), the field \(v^0_\omega\) belongs to
 \[
   \bigcap_{0<\alpha<1}C_c^\infty((0,1);C^\alpha_\sigma(\T^2))
 \]
 and solves the forced two-dimensional Euler equations with force
 \(g_\omega\) and zero initial datum. For all sufficiently small
 \(\nu>0\), the fields \(v_\omega^\nu\) satisfy a uniform
 \(L^\infty([0,1]\times\T^2)\) bound, independent of \(\omega\) and \(\nu\).
 For every \(\omega\) and every \(\alpha\in(0,1)\),
 \begin{equation}\label{eq:horizontal-convergence}
  \lim_{\nu\downarrow0}\norm{v^\nu_\omega-v^0_\omega}_{L^\infty(0,1;C^\alpha(\T^2))}
  =0,~~
  \lim_{\nu\downarrow0}\nu\int_0^1\norm{\nabla v^\nu_\omega(t)}_2^2\dd t=0 .
 \end{equation}
\end{proposition}

\begin{proof}
 The mean of \(v_\omega^\nu\) stays zero. First take the matched viscosity
 \(\nu=\nu^{(N)}\) with \(N\) sufficiently large.
 On the \(j\)-th stage, \(j\le N\),
 \cref{eq:B-sup,eq:stage-error,eq:global-reset,eq:all-small} give
 \begin{equation}\label{eq:early-L2}
  \norm{v_\omega^{\nu^{(N)}}(t)}_2
  \le \frac{C_M}{k_j\delta_j}\le C_Mk_j^{-1}j^3 .
 \end{equation}
 Indeed, the error divided by \((k_j\delta_j)^{-1}\) is bounded by a
 constant times \((\nu^{(N)}k_j^2\delta_j)^{M+1}\), uniformly bounded
 by \eqref{eq:all-small}. The same \(L^2\) bound holds throughout
 \(J_j\) by energy decay.

 Let \(\varpi:=\curl v_\omega^{\nu^{(N)}}\). Before \(T_N\) only finitely
 many smooth pulses are involved. The vorticity maximum principle gives,
 during stage \(j\),
 \begin{equation}\label{eq:early-vorticity}
  \norm{\varpi(t)}_\infty
  \le\int_0^t\norm{\curl g_\omega(s)}_\infty\dd s
  \le C_M\sum_{i\le j}\delta_i^{-1}\le C_Mj^4 .
 \end{equation}
 The spatial derivative cancels the factor \(k_i^{-1}\) in the force.
 For a mean-zero divergence-free vector field in two dimensions, one has
 \begin{equation}\label{eq:GN}
  \norm{v}_\infty\le
  C\norm{v}_2^{1/3}\norm{\curl v}_4^{2/3}+C\norm{v}_2 .
 \end{equation}
 Apply the Gagliardo--Nirenberg inequality with gradient exponent \(2/3\)
 \cite[Lecture~II, (2.2) and Remark~5]{Nirenberg} to the periodic lift on
 a fixed smooth disk containing a period cell. The norms on the disk
 are bounded by the corresponding periodic norms. Then use
 \(\norm{\nabla v}_4\le C\norm{\curl v}_4\) by periodic elliptic regularity.
 Thus \cref{eq:early-L2,eq:early-vorticity} yield
 \begin{equation}\label{eq:early-Linfty}
  \norm{v_\omega^{\nu^{(N)}}(t)}_\infty
  \le C_Mk_j^{-1/3}j^{11/3},~~ t\in I_j\cup J_j,\quad j\le N .
 \end{equation}

 For the tail, the force estimates give
 \begin{align}
  \int_{T_N}^1\norm{g_\omega(t)}_2\dd t
   &\le C_M\sum_{j>N}(k_j\delta_j)^{-1}
    \le C_Mk_N^{-1}N^3,\notag\\
  \int_{T_N}^1\norm{g_\omega(t)}_4^2\dd t
   &\le C_M\sum_{j>N}k_j^{-2}\delta_j^{-3}
    \le C_Mk_N^{-2}N^9 . \label{eq:tail-force}
 \end{align}
 The velocity energy inequality and \eqref{eq:global-reset} imply
 \begin{equation}\label{eq:tail-L2}
  \sup_{t\ge T_N}\norm{v_\omega^{\nu^{(N)}}(t)}_2\le C_Mk_N^{-1}N^3 .
 \end{equation}
 On time intervals separated from \(T_*\), test the vorticity equation
 against \(|\varpi|^2\varpi\). Moving the force derivative onto the test
 function and applying Young's inequality yield
 \begin{equation}\label{eq:L4-vorticity}
  \frac{\mathrm d}{\mathrm dt}\norm{\varpi(t)}_4^2
  \le\frac{3}{\nu^{(N)}}\norm{g_\omega(t)}_4^2 .
 \end{equation}
 Setting \(Y:=\int_{\T^2}|\varpi|^4\), we obtain
 \(Y'\le(6/\nu^{(N)})\norm{g_\omega}_4^2Y^{1/2}\). Regularization
 gives the integrated form of \eqref{eq:L4-vorticity} even when \(Y=0\).
 This estimate remains valid across \(T_*\) by integrating on either
 side and using continuity. \Cref{eq:early-vorticity,eq:tail-force,eq:viscosities}
 give
 \[
  \sup_{t\ge T_N}\norm{\varpi(t)}_4^2
   \le C_MN^8+C_M(\nu^{(N)})^{-1}k_N^{-2}N^9\le C_MN^8 .
 \]
 Combining with \cref{eq:GN,eq:tail-L2} gives
 \begin{equation}\label{eq:tail-Linfty}
  \sup_{t\ge T_N}\norm{v_\omega^{\nu^{(N)}}(t)}_\infty
    \le C_Mk_N^{-1/3}N^{11/3}.
 \end{equation}
 Since \(k_j=q^j\), \cref{eq:early-Linfty,eq:tail-Linfty} give the
 uniform velocity bound at the candidate viscosities.

 The regularity of \(v^0_\omega\) follows as in \eqref{eq:force-regularity},
 with \(\delta_j^{-r-1}\) in place of \(\delta_j^{-r-2}\).
 By \eqref{eq:exact-gradient},
 \(\mathcal P(v^0_\omega\cdot\nabla v^0_\omega)=0\) on every pulse,
 and \(\partial_tv^0_\omega=g_\omega\).
 The nonlinear term has \(C^\alpha\) norm bounded by
 \(C_\alpha k_j^{\alpha-1}\delta_j^{-2}\) on pulse \(j\) and therefore
 extends continuously by zero at \(T_*\). The identities hold globally.

 For fixed \(J\), \(\mu_j^\nu\to0\) for each \(j\le J\).
 Combining \cref{eq:B-small,eq:stage-error,eq:global-reset} on these
 finitely many stages gives uniform-in-time \(L^2\) convergence on
 \([0,T_J]\).
 Both velocities have bounded vorticity on this finite collection of
 stages uniformly as \(\nu\downarrow0\).
 Applying \eqref{eq:GN} to their difference gives uniform convergence
 on \([0,T_J]\times\T^2\). For any sufficiently small \(\nu\), choose \(N\)
 such that \(\nu^{(N+1)}<\nu\le\nu^{(N)}\).
 Then \(q^{-2}\le\nu/\nu^{(N)}\le1\).
 The estimates for \(j\le N\) remain valid since their dimensionless
 diffusivities only decrease. The same tail \(L^2\) estimate follows
 from \eqref{eq:global-reset}, and the tail vorticity estimate changes
 by at most a factor \(q^2\). This gives the uniform bound for all sufficiently small \(\nu\). Use \eqref{eq:early-Linfty} on the remaining stages with
 \(J<j\le N\) and \eqref{eq:tail-Linfty}, with the adjusted constant,
 after \(T_N\). The resulting upper bound tends to zero as \(J\to\infty\),
 uniformly for \(N\ge J\). The same vanishing tail bound holds for
 \(v^0_\omega\) directly from \eqref{eq:horizontal-limit}. This proves
 uniform convergence.

 To obtain convergence in the stated H\"older norms, fix
 \(p>2\) and put \(\beta=1-2/p\).
 The vorticity estimate on the tail extends to every such \(p\).
 Testing the vorticity equation with \(|\varpi|^{p-2}\varpi\), integrating
 the curl of the force by parts, and applying Young's inequality gives
 \[
  \frac{\mathrm d}{\mathrm dt}\norm{\varpi(t)}_p^2
       \le \frac{p-1}{\nu}\norm{g_\omega(t)}_p^2.
 \]
 As before, the inequality is understood in integrated form, using
 regularization at zero if necessary. The force estimate
 \eqref{eq:tail-force} holds with \(L^p\) in place of \(L^4\),
 by the same bound on the individual pulses. Thus the vorticity
 bounds in \(L^p\) are \(C_{M,p}j^4\) on stage \(j\le N\) and
 \(C_{M,p}N^4\) on the tail, uniformly in the viscosity band.
 Periodic elliptic regularity and Morrey's inequality give the same
 bounds in \(C^\beta\) for the velocity. Given \(\alpha<1\), choose
 \(p\) so that \(\alpha<\beta\). Interpolate between \(L^\infty\)
 and \(C^\beta\) for \(v^\nu_\omega-v^0_\omega\).
 On a fixed prefix, its \(L^\infty\) norm tends to zero and its
 \(C^\beta\) norm stays bounded. On the later stages and the tail,
 the exponential bounds \cref{eq:early-Linfty,eq:tail-Linfty}
 still dominate the polynomial \(C^\beta\) bounds after interpolation.
 The explicit field \(v^0_\omega\) has the same vanishing tail
 property directly from \eqref{eq:horizontal-limit}.
 This proves the first limit in \eqref{eq:horizontal-convergence}.

 Finally, \(v^0_\omega(1)=0\) and
 \[
  \int_0^1\langle g_\omega,v^0_\omega\rangle\dd t
   =\int_0^1\langle\partial_tv^0_\omega,v^0_\omega\rangle\dd t=0 .
 \]
 The horizontal Navier--Stokes energy identity and uniform convergence
 therefore prove the vanishing of horizontal viscous dissipation.
\end{proof}

\section{Fourier leakage and uniform phase selection}\label{sec:iteration}

We first estimate the average mass discarded by a sequence of Fourier
projections. A bound for its variation with viscosity will allow us
to choose a single realization of the force.

\subsection{Phase averaging and the retained scalar}

Let \(T_{j,\lambda}^\nu:=T_{\mu_j^\nu,\lambda}^{(k_j)}\) be the pulse
operator and \(H_j^\nu:=\exp(\nu\eta_j\Delta)\) the heat operator on the
following quiet interval. The matrix entries of the pulse operator vanish unless
\(m-\ell\in k_j\mathbb Z^2\), by the calculation following
\eqref{eq:stochastic-representation}. Write
\(\lambda=(\boldsymbol\zeta,z_0)\). Translation by \(z_0/k_j\)
conjugates \(T_{j,(\boldsymbol\zeta,0)}^\nu\) to \(T_{j,\lambda}^\nu\),
multiplying its \((\ell,m)\) entry by
\(e^{2\pi i(\ell-m)\cdot z_0/k_j}\).
Conditioning on the preceding stages fixes \(h\). Averaging over the
independent block parameter then gives
\begin{align}\label{eq:energy-recursion}
 \E_{\omega_j}|\widehat{T_{j,\omega_j}^\nu h}(m)|^2
 &=\sum_\ell K_j^\nu(\ell,m)|\widehat h(\ell)|^2,\nonumber\\
 K_j^\nu(\ell,m):&=\E_\lambda
     |\widehat{T_{j,\lambda}^\nu e_\ell}(m)|^2,~~ \sum_{m}K_{j}^{\nu}(\ell,m)\le 1.
\end{align}
Indeed, distinct input indices contributing to \(m\) differ by a
nonzero element of \(k_j\mathbb Z^2\), so their cross terms vanish.
One first computes with finite Fourier sums and then uses contractivity
to pass to \(L^2\). By Parseval's identity, the row sums are at most one.

Use the weight \(w_j(\ell):=W_{k_j}(\ell)\) and let
\begin{equation}\label{eq:iteration-weight}
 \Gamma_j:=\{\ell\in\mathbb Z^2:|\ell|\ge Rk_j\},~~
 \widehat{\Pi_j h}(\ell):=\mathbf 1_{\Gamma_j}(\ell)\widehat h(\ell),
\end{equation}
where the latter denotes orthogonal Fourier projection onto \(\Gamma_j\).
Choose an integer \(J\) with \(1/J\le\mu_*\) and set
\[
 a_j:=\min\{\nu^{(j)},\nu^{(J)}\}.
\]
For all \(0\le\nu\le a_j\), every stage \(i\le j\) satisfies
\(\mu_i^\nu\le\mu_*\) by \eqref{eq:all-small}, applied with
\(N=\max(j,J)\). Since \(k_{i+1}=qk_i\), \Cref{prop:cell} gives
\begin{equation}\label{eq:K-drift}
 \sum_m w_{i+1}(m)K_i^\nu(\ell,m)\le\tfrac12 w_i(\ell)
 ~(\ell\in\Gamma_i,\ i\le j,\ 0\le\nu\le a_j).
\end{equation}

Fix \(R\) at or above the threshold of \cref{prop:cell}. We will choose
the nonzero integer \(\ell_0\in\Gamma_1\) below and set
\[
 \theta_0(x):=\sqrt2\cos(2\pi\ell_0\cdot x).
\]
In particular \(\norm{\theta_0}_2=1\) and \(\norm{\theta_0}_\infty=\sqrt2\).
For each viscosity and phase sequence, define
\begin{equation}\label{eq:truncated-recursion}
 h_0^\nu:=\theta_0,~~
 \mathcal R_j^\nu:=(\mathrm{Id}-\Pi_{j+1}) T_{j,\omega_j}^\nu h_{j-1}^\nu,~~
 h_j^\nu:=H_j^\nu\Pi_{j+1} T_{j,\omega_j}^\nu h_{j-1}^\nu .
\end{equation}
These quantities depend on \(\omega\), but we suppress that dependence in the notation.
Let \(E_j^\nu:=\norm{\mathcal R_j^\nu}_2\).
For each fixed \(\nu\le a_j\), \cref{eq:energy-recursion,eq:K-drift}
imply
\begin{equation}\label{eq:expected-leak}
 \E_\omega (E_j^\nu)^2\le 2^{-j}w_1(\ell_0).
\end{equation}
In fact, if \(\mathcal W_i:=\E_\omega\sum_m w_{i+1}(m)|\widehat h_i^\nu(m)|^2\),
then \(\mathcal W_0=w_1(\ell_0)\) and
\(\E_\omega(E_i^\nu)^2+\mathcal W_i\le \mathcal W_{i-1}/2\) for \(i\le j\).
Here \(w_{i+1}=1\) on discarded modes, and the heat step does not increase
the weighted energy of the retained modes.

\subsection{Variation with viscosity}

We adapt the phase-selection argument of Liss, Luan, and
Tan~\cite[Section~4.4]{LLT} to the viscosity-dependent transporting
velocities arising from the isolated pulse responses. The additional
parameter dependence is controlled by differentiating the damped-response
formula.

\begin{lemma}
 With the choices above there is a constant \(C\), independent of
 \(j,\ell_0,\omega\), such that
 \begin{equation}\label{eq:uniform-leak}
  \E_\omega\Big(\sup_{0\le\nu\le a_j}E_j^\nu\Big)
  \le C\bigl(2^{-j}w_1(\ell_0)
                [1+j+\log(2+|\ell_0|)]\bigr)^{1/3}.
 \end{equation}
\end{lemma}

\begin{proof}
 Write \(t_i=s_i+\delta_i\). Let \(h^\nu(t)\) evolve as in
 \eqref{eq:truncated-recursion} up to \(t_j\), applying \(\Pi_{i+1}\)
 at \(t_i\) for \(i<j\) but not at \(t_j\). Between projections it solves
 the advection--diffusion equation with drift \(\bar v_\omega^\nu\).
 The projections contract \(L^2\) and \(H^1\), and the drift vanishes on
 quiet intervals. By the energy and gradient estimates and
 \eqref{eq:pulse-reset}, for every \(\nu\ge0\),
 \begin{equation}\label{eq:retained-energy}
  \sup_{t\le t_j}\norm{h^\nu(t)}_2\le1,~~
  \norm{\nabla h^\nu}_{L^2(0,t_j;L^2)}\le C L_j,~~
  L_j:=(1+\norm{\nabla\theta_0}_2)e^{2S_1j}.
 \end{equation}
 For \(\nu>0\), the energy identity also gives
 \(\norm{\nabla h^\nu}_{L^2(0,t_j;L^2)}\le C\nu^{-1/2}\).

 By differentiating \eqref{eq:damped-response}, the absolute value of
 the differentiated kernel is bounded by one, since
 \(|(1-\mu(s-r))e^{-\mu(s-r)}|\le1\).
 Hence \(\norm{\partial_\mu B_{\mu,\lambda}}_{L^\infty_{s,x}}\le S_0\)
 and
 \(\norm{\partial_\nu V_i^\nu}_{L^\infty_{t,x}}\le 4\pi^2 S_0 k_i\).
 Thus, uniformly in \(\nu\ge0\) and \(\omega\),
 \begin{equation}\label{eq:drift-parameter}
  \norm{\partial_\nu\bar v^\nu_\omega}_{L^2(0,t_j;L^\infty)}
  \le C\Big(\sum_{i\le j}k_i^2\delta_i\Big)^{1/2}\le C k_j .
 \end{equation}

 Fix \(\nu>0\). Let \(z\) be the energy solution of the linear equation
 \[
  \partial_t z+\bar v_\omega^\nu\cdot\nabla z
    =\nu\Delta z+\diver
           \bigl(\nabla h^\nu-(\partial_\nu\bar v_\omega^\nu)h^\nu\bigr),
  \qquad z(0)=0,
 \]
 between projections, with \(z(t_i^+)=\Pi_{i+1}z(t_i^-)\) at each
 \(t_i\), \(i<j\). Standard linear parabolic energy theory applies
 successively on the finitely many intervals, since the drift is
 bounded and the vector field inside the divergence belongs to
 \(L^2(0,t_j;L^2)\). Applying the \(L^2\) energy estimate and summing
 across the contractive projections gives
 \[
  \sup_{t\le t_j}\norm{z(t)}_2^2+
    \nu\norm{\nabla z}_{L^2(0,t_j;L^2)}^2
   \le \frac{C}{\nu}
    \norm{\nabla h^\nu-(\partial_\nu\bar v_\omega^\nu)h^\nu}_{L^2(0,t_j;L^2)}^2.
 \]

 To identify \(z\) with the viscosity derivative, let
 \(z_\tau=(h^{\nu+\tau}-h^\nu)/\tau\) for \(0<|\tau|<\nu/2\).
 It satisfies the same initial and projection conditions as \(z\).
 The difference \(z_\tau-z\) solves the equation with drift
 \(\bar v_\omega^{\nu+\tau}\), diffusivity \(\nu+\tau\), and divergence
 source
 \[
  -\left(\frac{\bar v_\omega^{\nu+\tau}-\bar v_\omega^\nu}{\tau}
           -\partial_\nu\bar v_\omega^\nu\right)h^\nu
  +\tau\nabla z-(\bar v_\omega^{\nu+\tau}-\bar v_\omega^\nu)z.
 \]
 On this finite collection of intervals, the damped-response formula
 gives convergence of the drift difference quotient to its derivative
 in \(L^2(0,t_j;L^\infty)\), and convergence of the drift itself in
 the same space. By the energy bounds for \(h^\nu\) and \(z\), the
 displayed source tends to zero in \(L^2(0,t_j;L^2)\).
 Since \(\nu+\tau\ge\nu/2\), the energy estimate across the projections
 yields \(\sup_{t\le t_j}\norm{z_\tau(t)-z(t)}_2\to0\).
 Consequently,
 \(\partial_\nu\mathcal R_j^\nu=(\mathrm{Id}-\Pi_{j+1})z(t_j)\).
 By the energy estimate for \(z\),
 \[
  \norm{\partial_\nu\mathcal R_j^\nu}_2
    \le C\nu^{-1/2}
       \bigl(\norm{\nabla h^\nu}_{L^2(0,t_j;L^2)}
               +\norm{\partial_\nu\bar v_\omega^\nu}_{L^2(0,t_j;L^\infty)}
       \bigr).
 \]
 Using \cref{eq:retained-energy,eq:drift-parameter} and the positive-viscosity
 gradient bound, we obtain the deterministic bound
 \[
  b_j(\nu):=C\left(\min\{\nu^{-1},L_j\nu^{-1/2}\}
                      +k_j\nu^{-1/2}\right)
 \]
 for the norm of the derivative. Splitting the integral at \(L_j^{-2}\)
 when necessary gives
 \[
  \int_0^{a_j}\min\{\nu^{-1},L_j\nu^{-1/2}\}\dd\nu
   =\begin{cases}
       2L_j\sqrt{a_j}\le2, & a_j\le L_j^{-2},\\
       2+\log(a_jL_j^2), & a_j>L_j^{-2}.
     \end{cases}
 \]
 Moreover, by \eqref{eq:viscosities}, \(a_j\le\nu^{(j)}<1\), and
 \[
  \log L_j\le C[j+\log(2+|\ell_0|)],~~
  k_j\sqrt{a_j}\le k_j\sqrt{\nu^{(j)}}\le Cj.
 \]
 Consequently,
 \[
  \int_0^{a_j}b_j(\nu)\dd\nu\le C[1+j+\log(2+|\ell_0|)].
 \]

 To include \(\nu=0\), compare \(h^\nu\) with the scalar \(h^0\)
 transported without diffusion, with the same projections. The
 difference solves the equation with drift \(\bar v^\nu_\omega\) and
 diffusivity \(\nu\), zero initial value, and source
 \(\diver\bigl(\nu\nabla h^0-(\bar v^\nu_\omega-\bar v^0_\omega)h^0\bigr)\).
 By \eqref{eq:retained-energy} at zero viscosity and
 \eqref{eq:drift-parameter}, the energy estimate across the projections
 gives
 \[
  \sup_{t\le t_j}\norm{h^\nu(t)-h^0(t)}_2
  \le C\sqrt{\nu}\,(L_j+k_j).
 \]
 Thus \(\mathcal R_j^\nu\to\mathcal R_j^0\) in \(L^2\). Since \(b_j\) is
 locally bounded on \((0,a_j]\), the mean value inequality gives local
 Lipschitz continuity of \(\nu\mapsto\mathcal R_j^\nu\). The fundamental
 theorem of calculus in \(L^2\) yields, for \(0<\nu_1<\nu_2\le a_j\),
 \[
  \norm{\mathcal R_j^{\nu_2}-\mathcal R_j^{\nu_1}}_2
     \le\int_{\nu_1}^{\nu_2}b_j(\nu)\dd\nu.
 \]
 By continuity at zero and the integrability of \(b_j\), the inequality
 also holds for \(\nu_1=0\). This proves absolute continuity on
 \([0,a_j]\).

 As \(E_j^\nu\le1\), the chain rule for the cube of the Hilbert-space
 norm gives
 \[
   \sup_{0\le\nu\le a_j}(E_j^\nu)^3
   \le (E_j^0)^3+3\int_0^{a_j} (E_j^\nu)^2 b_j(\nu)\dd\nu .
 \]
 The cube of the norm is continuously differentiable, including at
 zero, so this estimate holds without excluding points where
 \(\mathcal R_j^\nu=0\).
 For each fixed viscosity the finite-stage solutions depend continuously
 on the translation phases for each choice of orientations. Together
 with continuity in viscosity, this gives joint measurability, and the
 supremum can be taken over a countable dense subset. Take expectation,
 apply Tonelli's theorem and \eqref{eq:expected-leak}, and use
 \((E_j^0)^3\le(E_j^0)^2\) and the integral bound for \(b_j\).
 Jensen's inequality then gives \eqref{eq:uniform-leak}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  band/.style={diagram box,text width=5.5cm,minimum height=11mm},
  arrow/.style={diagram arrow}
]
 \node[diagram focus,minimum width=5.1cm] (input) at (0,0)
   {Retained input \(h_{j-1}^\nu\) on \(\Gamma_j\)};
 \node[diagram box,minimum width=5.1cm] (mixed) at (0,-1.22)
   {Pulse output \(T_{j,\omega_j}^\nu h_{j-1}^\nu\)};
 \node[band,diagram focus] (high) at (-3.47,-2.72)
   {Project onto \(\Gamma_{j+1}\)\\
     Heat gives \(h_j^\nu\)};
 \node[band] (low) at (3.47,-2.72)
   {Discarded output \(\mathcal R_j^\nu\)\\
     Charge its \(L^2\) norm};
 \node[band,diagram focus] (endhigh) at (-3.47,-4.34)
   {At \(j=N\), norm at most \(e^{-R^2}\)};
 \node[band] (endlow) at (3.47,-4.34)
   {Choose phases controlling\\
     \(\sum_j\sup_{0\le\nu\le a_j}\norm{\mathcal R_j^\nu}_2\)};
 \draw[arrow] (input.south) -- (mixed.north);
 \draw[arrow] ([xshift=-8mm]mixed.south) -- (high.north);
 \draw[arrow] ([xshift=8mm]mixed.south) -- (low.north);
 \draw[arrow] (high.south) -- (endhigh.north);
 \draw[arrow] (low.south) -- (endlow.north);
\end{tikzpicture}
\caption{Retained and discarded Fourier outputs. Contractivity bounds
the final contribution of discarded outputs by the sum of their norms.}
\label{fig:iteration}
\end{figure}

\FloatBarrier
\subsection{Completion of the main proof}

\begin{proposition}\label[proposition]{prop:averaged}
 Given \(\varepsilon\in(0,1)\), one can choose \(R,\ell_0\) and a single
 phase sequence \(\omega_*\) such that, whenever
 \(\nu^{(N+1)}<\nu\le\nu^{(N)}\) and \(N\ge J\),
 \[
  \norm{\bar\theta_{\omega_*}^\nu(T_N)}_2\le \tfrac12\sqrt\varepsilon .
 \]
\end{proposition}

\begin{proof}
 Increase \(R\), if needed, so that \(e^{-R^2}\le\sqrt\varepsilon/4\).
 The Fourier contraction remains valid by \Cref{lem:fourier} and \Cref{prop:cell}.
 Then choose \(|\ell_0|\) large enough that the sum over \(j\) of the
 right side of \eqref{eq:uniform-leak} is less than \(\sqrt\varepsilon/8\).
 This is possible since \(w_1(\ell_0)=(Rk_1/|\ell_0|)^\sigma\) for
 \(\ell_0\in\Gamma_1\), and the geometric factor in \(j\) is summable
 even with the polynomial factor in that bound.
 Tonelli's theorem gives
 \[
  \E_\omega\Big(\sum_j\sup_{0\le\nu\le a_j} E_j^\nu\Big)
     \le\sqrt\varepsilon/8.
 \]
  Markov's inequality gives a realization
 \(\omega_*\) for which this sum is at most \(\sqrt\varepsilon/4\).
 For fixed \(\nu\) in the stated band, one has \(\nu\le a_j\) for
 every \(j\le N\). At each successive stage, the full comparison scalar
 differs from the retained scalar by the propagated previous
 difference and the contribution of \(\mathcal R_j^\nu\). Both the pulse
 and the heat operator contract \(L^2\), so the difference at \(T_N\)
 is at most \(\sum_{j\le N}E_j^\nu\) (see \cref{fig:iteration}).
 The final retained output is supported on \(\Gamma_{N+1}\) and
 has norm at most one before the final heat step. Its heat multiplier is
 bounded by
 \[
  \exp(-4\pi^2\nu\eta_N R^2 k_{N+1}^2)
    \le e^{-R^2},
 \]
 because \(\nu/\nu^{(N)}\ge q^{-2}\) in this band. The two bounds
 prove the proposition.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
 Fix the phase sequence from \cref{prop:averaged} and take
 \[
  u_0(\mathbf x)=(0,0,\theta_0(x)),~~
  f(t,\mathbf x)=(g_{\omega_*,1}(t,x),g_{\omega_*,2}(t,x),0).
 \]
 They are independent of viscosity and have zero spatial mean, by the
 choice of \(\theta_0\) and \cref{prop:force}. By \cref{prop:force,prop:classical}
 and \eqref{eq:embedding}, the resulting velocity \(u^\nu\) solves
 \eqref{eq:NS-main} classically on the full interval and has the stated
 parabolic H\"older regularity. If \(\widetilde u^\nu\) is another classical
 solution with the same data, the standard energy estimate for
 \(w=\widetilde u^\nu-u^\nu\) gives
 \[
  \frac12\frac{\mathrm d}{\mathrm dt}\norm{w}_2^2
       +\nu\norm{\nabla w}_2^2
  \le \norm{\nabla u^\nu}_\infty\norm{w}_2^2.
 \]
 Since \(w(0)=0\) and \(\nabla u^\nu\) is bounded on the full interval for
 each fixed \(\nu>0\), Gronwall's inequality yields uniqueness of the
 velocity among all classical three-dimensional solutions.
 For \(N\) sufficiently large and
 \(\nu^{(N+1)}<\nu\le\nu^{(N)}\), \Cref{prop:transfer,prop:averaged}
 give
 \[
  \norm{\theta_{\omega_*}^\nu(T_N)}_2
   \le \tfrac12\sqrt\varepsilon+C_M\sqrt2 N^{-M}
   \le\sqrt\varepsilon .
 \]
 Choosing \(\nu_0\) to be a sufficiently small matched viscosity
 ensures this estimate in every band below it.
 By \eqref{eq:scalar-energy},
 \(\mathcal D_\nu(u^\nu;1)\ge D^\nu_\theta(T_N)\ge(1-\varepsilon)/2\).
 The scalar maximum principle and \cref{prop:horizontal} give
 the uniform velocity bound. This proves the theorem.
\end{proof}

\section*{Acknowledgments}

T.Tao is partially supported by the NSF of China under Grant 12371234 and 12671282.\\

\textbf{Data availability statement}

Data sharing is not applicable to this article as no datasets were generated or analysed during the current study.\\

\textbf{Conflict of interest}

On behalf of all authors, the corresponding author states that there is no conflict of interest.

\Needspace{6\baselineskip}

\begingroup
\small\raggedright
\setlength{\parindent}{1em}
\hypersetup{urlcolor=black}
\paperauthorcontacts
\endgroup

\end{document}